\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\setlist{leftmargin=2.2em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\newcommand{\Res}{\operatorname{Res}}
\newcommand{\cW}{\mathcal{W}}

\newcommand{\bJ}{\mathbf{J}}
\newcommand{\bJt}{\widetilde{\mathbf{J}}}
\newcommand{\bS}{\mathbf{S}}
\newcommand{\Jc}{\mathcal{J}}
\newcommand{\Ic}{\mathcal{I}}
\newcommand{\tH}{\widetilde{H}}
\newcommand{\fF}{\mathfrak{F}}
\newcommand{\sS}{\mathsf{S}}
\newcommand{\sT}{\mathsf{T}}
\newcommand{\cS}{\mathcal{S}}

\title[A two-variable family containing the fifth-order mock theta functions, II]{A two-variable family containing the fifth-order mock theta functions, II: the modular group}
\author{Mario Klingemann}
\address{Munich, Germany}
\date{27 December 2026}

\begin{document}

\begin{abstract}
The first part of this series proved an exact formula for the family $F(z;q)=\sum_{n\ge0}z^nq^{n(n+1)/2}(-q;q)_n$, which contains Ramanujan's fifth-order mock theta functions $\psi_1$ and $\psi_0$: a state integral of Faddeev's quantum dilogarithm with a kernel, plus state integrals times a series in the dual nome. Here the state integrals at $z$ and $zq$ are assembled into a $3\times3$ matrix, which is the quotient of a frame of $q$-series with first row $(1,F(z;q),F(zq;q))$ by a frame of series in the dual nome. Under the group $\Gamma_0(2)$, acting on $z=e^{2\pi ia}$ as on a Jacobi variable, the frame is multiplied by a cocycle of state integrals. The cocycle of an element with lower row $(C,D)$ is holomorphic on the plane cut along $Cx+D\le0$; for the generator $x\mapsto x/(1+2x)$ this domain is shown to be exact. With a second variable $y$ in place of $-q$ in the Pochhammer symbol the exact formula holds for the whole family, the dual series is the same function at the dual point, and the full modular group acts on one frame, with a cocycle of state integrals whose law holds up to explicit rational matrices. At the fixed point $y=-q^{1/2}$ of the inversion the frame contains the mock theta functions $\varphi_0$, $\varphi_1$, and their transformation law is obtained with the remainder as a pair of state integrals with a kernel.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The subject}
Part I of this series \cite{I} studied the family
\[
F(z;q)=\sum_{n\ge0}z^n\,q^{n(n+1)/2}\,(-q;q)_n ,
\]
which contains Ramanujan's fifth-order mock theta functions $\psi_1(q)=F(1;q)$ and $\psi_0(q)=q\,F(q;q)$. Its main result is an exact formula: with $q=e^{2\pi ix}$, $p=e^{-\pi i/x}$ and $z=e^{2\pi ia}$, the function $F$ is a state integral of Faddeev's quantum dilogarithm with a kernel, plus two state integrals without kernel times a second series $\cW$ in the dual nome. The mock theta laws of $\psi_0$, $\psi_1$ under $x\mapsto-1/x$ are the cases $z=1$ and $z=q$ of this formula.

This part is about the modular group. For the mock theta functions themselves the answer is classical: they are, up to powers of $q$, components of vector-valued mock modular forms. For the family the answer has another form. The functions $F(z;q)$ and $F(zq;q)$, together with the constant $1$ and two rows of theta-like series, form a $3\times3$ matrix $\bJ(a;x)$, the \emph{frame}, and under an element $g$ of $\Gamma_0(2)$ the frame is multiplied from the right by a matrix $\Omega_g(a,x)$ of state integrals. The entries of $\Omega_g$ are not $q$-series. They continue analytically from the upper half-plane across a part of the real axis, to the plane cut along a half-line, while the frame itself has no meaning at real $x$. This is the behaviour that Zagier called quantum modularity, in the holomorphic form of Garoufalidis and Zagier \cite{GZ}, with a Jacobi variable $a$ as in the modular $q$-difference equations of Garoufalidis and Wheeler \cite{GW}. The equation here is
\begin{equation}\label{eq:intro-L}
y(a)-zq\,y(a+x)-zq^2\,y(a+2x)=1 ,
\end{equation}
which $F$ satisfies as a function of $a$.

\subsection{Results}
Let $x\in\HH$. The precise statements are in the sections named.

\smallskip\noindent\textbf{(A) The matrix of state integrals} (Sections \ref{sec:matrix}, \ref{sec:cont}). The six state integrals of Part I at $a$ and $a+x$ form a matrix $\bS(a,x)$ with
\[
\bS(a,x)=\bJt(a;x)^{-1}\,\Delta(a,x)\,\bJ(a;x) ,
\]
where $\bJt$ is a frame of series in the dual nome with first row $(1,\ pT\cW(p^2T),\ -\cW(T))$, and $\Delta$ is diagonal and elementary. So the dual series is recovered from $F$ and the state integrals. The matrix $\bS$ is holomorphic in $(a,x)$ for all $x\in\C\setminus(-\infty,0]$, and $\det\bS$ is an exponential function.

\smallskip\noindent\textbf{(B) The generators of $\Gamma_0(2)$} (Sections \ref{sec:Tgamma}, \ref{sec:across}). The frame is multiplied by a constant matrix under $x\mapsto x+1$. For $\gamma=\bigl(\begin{smallmatrix}1&0\\2&1\end{smallmatrix}\bigr)$, $x'=x/(1+2x)$ and $a'=a/(1+2x)$,
\begin{gather*}
\bigl(1,\ F(z';q'),\ F(z'q';q')\bigr)=\bigl(1,\ F(z;q),\ F(zq;q)\bigr)\;\Omega_\gamma(a,x),\\
\Omega_\gamma(a,x)=\bS(a,x+1)^{-1}\;\overline{\bS\bigl(-\bar a',\,1-\bar x'\bigr)} ,
\end{gather*}
where $z'=e^{2\pi ia'}$, $q'=e^{2\pi ix'}$, and the matrix $\Omega_\gamma$ is holomorphic in $(a,x)$ for $x\in\C\setminus(-\infty,-\frac12]$, a domain that contains the fixed point $0$ of $\gamma$.

\smallskip\noindent\textbf{(C) The group $\Gamma_0(2)$} (Section \ref{sec:group}). For every $g=\bigl(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\bigr)\in\Gamma_0(2)$ with $C\ne0$ a word in the generators gives $\bJ(g\cdot(a,x))=\Lambda_g\,\bJ(a;x)\,\Omega_g(a,x)$, with $\Lambda_g$ elementary and $\Omega_g$ a product of matrices $\bS^{\pm1}$ and their conjugates, holomorphic for $Cx+D\notin(-\infty,0]$. Two words for the same element give the same $\Omega_g$, and $\Omega_{g_1g_2}(P)=\Omega_{g_2}(P)\,\Omega_{g_1}(g_2\cdot P)$ for lower left entries of one sign (Theorem \ref{thm:cocycle}) and for all signs (Corollary \ref{cor:rel}).

\smallskip\noindent\textbf{(D) The domain is exact} (Section \ref{sec:boundary}). The matrix $\bS$ has no continuation across the negative real axis that is holomorphic in $(a,x)$, and $\Omega_\gamma$ has none across $(-\infty,-\frac12)$. At $x=0$ the perturbative series of $F$ is transformed by the convergent Taylor series of $\Omega_\gamma$ (Proposition \ref{prop:pert}).

\smallskip\noindent\textbf{(E) The second variable} (Section \ref{sec:second}). The series $F$ and $\cW$ are the cases $y=-q$ and $y=q^{1/2}$ of
\[
\fF(z,y;q)=\sum_{n\ge0}z^n\,q^{n(n+1)/2}\,(y;q)_n ,
\]
and the exact formula of Part I holds for the whole family, with the dual series $\fF$ at the dual point: Theorem \ref{thm:Y}, for every $y$.

\smallskip\noindent\textbf{(F) The full modular group} (Section \ref{sec:full}). With the second variable there is one frame $\bJ(P)$, where the point $P$ consists of $a$, $x$ and a number $c_0$ with $y=-q\,e^{2\pi ic_0}$, on which both generators of $SL_2(\Z)$ act: $\bJ(\sS\cdot P)=\Lambda_\sS\,\bJ(P)\,W(P)^{-1}$ with a matrix $W$ of state integrals, and $\bJ(\sT\cdot P)=\Theta\,\bJ(P)$. Every element with $C\ne0$ gets a matrix $\Omega_{\hat g}$, meromorphic for $Cx+D\notin(-\infty,0]$. The inverse of $W$ is the complex conjugate of $W$ at a reflected point, two words for the same element give the same matrix up to an explicit rational factor, and the cocycle law holds for the whole group up to such factors (Theorem \ref{thm:full}).

\smallskip\noindent\textbf{(G) The fixed point} (Section \ref{sec:fixed}). The point $y=-q^{1/2}$ is fixed by the inversion. There the frame contains the fifth-order functions $\varphi_0$, $\varphi_1$, which are transformed into themselves with the $S$-matrix of the Rogers--Ramanujan functions; the remainder is a pair of kernel integrals, and a combination of Mordell integrals (Theorem \ref{thm:phi}).

\subsection{Earlier work}
\emph{The notion.} Holomorphic quantum modular forms, scalar and matrix-valued, are described by Garoufalidis and Zagier in \cite[Section 5.4]{GZ2}, see also \cite[Section 5.4]{GZ}: a matrix $Q$ of functions on $\C\setminus\R$ such that $W_\gamma(\tau)=Q(\gamma\tau)^{-1}j_\gamma(\tau)\,Q(\tau)$, with a factor of automorphy $j_\gamma$, extends holomorphically to $\C_\gamma=\{\tau:c\tau+d\notin(-\infty,0]\}$ for every $\gamma$. These are the domains $D_g$ of this paper. Garoufalidis and Wheeler \cite{GW} put a Jacobi variable into the definition: a linear $q$-difference equation is modular if the cocycle $\Omega_\gamma(z,\tau)$ of a fundamental matrix, with $z\mapsto z/(c\tau+d)$, extends to a meromorphic function on $\C\times\C_\gamma$ \cite[Definition 1.1]{GW}; see also \cite[Chapter 8]{W}. The quantum Jacobi forms of Bringmann and Folsom \cite{BF} are a different notion: scalar functions on $\Q\times\Q$ whose modular and elliptic defects are continuous or analytic on a subset of $\R\times\R$.

\emph{Examples.} For the figure-eight knot the matrix of \cite{GZ2} is a cocycle of state integrals at the inversion; that it extends to $\C_\gamma$ for every $\gamma$ is stated there as an observation, with a proof announced. The frame with a first column $(1,0,0)^{\!\top}$ and a solution of an inhomogeneous equation in the first row is in \cite[(12)]{GGMW}, where the cocycle at the inversion is shown to be a matrix of state integrals with a kernel \cite[Theorem 10]{GGMW}. In \cite{GW} the generalised $q$-hypergeometric equation, the equation of the figure-eight knot, its inhomogeneous version and a deformation with a second variable are proved to be modular \cite[Theorems 1.4, 1.7 to 1.9]{GW}; for the figure-eight equation the monodromy is modular on a subgroup of index three, conjugate to $\Gamma_0(2)$, and the corresponding state integrals are deferred to later work \cite[p.~10]{GW}. A cocycle of state integrals with a Jacobi variable on $SL_2(\Z)$, for a homogeneous equation, is in \cite[Theorem 3.2]{GRW}; descendant state integrals at the inversion for a pretzel knot are in \cite[Theorem 4]{AGL}; scalar holomorphic quantum modular forms on $\Gamma_0(N)$ are treated in \cite{MR}.

\emph{The relation to this paper.} The frame $\bJ$ is an instance of these notions, for the equation \eqref{eq:intro-L} and its deformation in $y$. This equation is not in the class of \cite[Theorem 1.4]{GW}: its solution is the confluent series ${}_2\phi_2(y,q;0,0;q,-zq)$, the Newton polygon of the equation has a slope, and its state integrals have one Faddeev function and a Gaussian, as those of the figure-eight knot, and not a balanced quotient. The step from the inversion to a general element (Theorems \ref{thm:group} and \ref{thm:words2}) uses the argument of \cite[Theorem 1.2 (c)]{GW}: the cocycle is written as a product along a continued-fraction word, and the domain comes out of a chain of inequalities. Our theorems are not instances of that statement, because $\Gamma_0(2)$ does not contain the inversion and because the translation acts here with an elementary factor and, with the second variable, with a shift; in \cite{GW} a subgroup is avoided by averaging the monodromy. In \cite{GW} the cocycle law is formal, since one fundamental matrix is given on both sides of the real axis. Here the frames exist on one side only, and the cocycle law has to be proved; a uniqueness argument with Laurent series, used in \cite[Corollary 5.5 and the remark after it]{GW} to identify solutions, is the nearest relative of Lemmas \ref{lem:U0} and \ref{lem:U}. Proposition \ref{prop:pert}, on the perturbative series, is the analogue for our family of the refined quantum modularity conjecture of \cite[Section 4.5]{GZ}; for knots that statement is a conjecture.

What we did not find in the literature is: mock theta functions as entries of such a frame; a cocycle of state integrals written out on $\Gamma_0(2)$; and a proof that a domain $\C_\gamma$ cannot be enlarged (in \cite[p.~5]{GW} it is remarked, without proof, that the cocycle of $-1$ in general does not extend beyond $\C\setminus\R$). The search behind this sentence went through the papers that cite \cite{GZ}, \cite{GW}, \cite{GGMW} and related ones (468 candidates, most of them judged from the abstract; the record is in the project repository). We claim no priority. The transformation law of $\varphi_0$, $\varphi_1$ with Mordell integrals is classical in another form, see Remark \ref{rem:phi} (d).

\subsection{About the proofs}
Given Part I, statement (A) is linear algebra, and the continuation in $x$ is an estimate of Faddeev's function on a line. The continuation of $\Omega_\gamma$ across $(-\frac12,0)$ uses a second matrix, the complex conjugate of $\bS$ at the reflected point, and the word $\sT\sigma \sT^2\sigma \sT$ for $\gamma$. The cocycle property is not a formal consequence of the frame identities. We prove it on the lower half-plane, where $|q|>1$: there the equation \eqref{eq:intro-L} has no solutions in Laurent series (Lemmas \ref{lem:U0}, \ref{lem:U}), so a matrix with the right covariance under the shifts $a\mapsto a+1$ and $a\mapsto a+x$ is the identity, and the result is continued to the upper half-plane through the real interval on which the cocycle is holomorphic. With the second variable the relations of the modular group are checked one by one: for $\sS^4=1$ the product of the elementary factors is computed and equals $1$, which gives the statement on the upper half-plane directly, and the other relations hold on cut planes (Theorem \ref{thm:full}). The exactness of the domain comes from the two monodromies of the lower block of $\bS$ at a negative rational point, which are not conjugate.

The results are formalised in Lean~4, in the form in which they were first written down in the project repository; Section \ref{sec:comp} lists the declarations and describes the programs that test the statements numerically. The use of AI tools is described at the end of the paper.

\subsection{Plan}
Section \ref{sec:setting} recalls the notation of Part I and defines the frames. Sections \ref{sec:matrix} to \ref{sec:boundary} treat the family $F$ and the group $\Gamma_0(2)$, in the order of (A) to (D). Sections \ref{sec:second} to \ref{sec:fixed} treat the second variable, the full group and the fixed point. Section \ref{sec:comp} describes the formalisation and the programs that test the statements numerically.

\section{Setting}\label{sec:setting}

\subsection{From Part I}
Let $x\in\HH$, $b=x^{1/2}$ with $\re b>0$, $q=e^{2\pi ix}$ and $p=e^{-\pi i/x}$; fractional powers are $q^\alpha=e^{2\pi ix\alpha}$ and $p^\alpha=e^{-\pi i\alpha/x}$. For $a\in\C$ let
\[
\zeta=e^{\pi ia},\qquad z=\zeta^2,\qquad\tilde\zeta=e^{\pi ia/x},\qquad T=p\,\tilde\zeta^2 .
\]
The series are $F(z)=F(z;q)=\sum_{n\ge0}z^nq^{n(n+1)/2}(-q;q)_n$ and $\cW(T)=\cW(T;p)=\sum_{k\ge0}(-T)^kp^{k^2+k}(p;p^2)_k$. Faddeev's function is $\Phi_b(y)=(-q^{1/2}e^{2\pi by};q)_\infty/(-p\,e^{2\pi y/b};p^2)_\infty$, and
\[
I(u)=\int_L\frac{e^{-\pi iy^2+2\pi uy}}{\Phi_b(y)}\,dy,\qquad J(u)=\int_L\frac{e^{-\pi iy^2+2\pi uy}}{\Phi_b(y)\,(1+e^{2\pi y/b})}\,dy,\qquad L=e^{-i\delta_0}\R,
\]
with $0<\delta_0<\pi/2-\arg b$; the integrals do not depend on $\delta_0$. Further $P=2^{-1/2}q^{-1/6}p^{-1/24}/b$ and $c=e^{-\pi i/4}2^{-1/2}q^{-1/24}p^{1/12}$. With these, \cite[Theorem 2.1]{I} is
\begin{equation}\label{eq:Z}
F(z)=i\,P\,e^{-\pi ia}\Bigl[J(a/b)-I\bigl((a-1)/b\bigr)\,\cW(T)+p\,T\,I(a/b)\,\cW(p^2T)\Bigr]\qquad(a\in\C),
\end{equation}
and \cite[Theorem 2.2]{I} is
\begin{equation}\label{eq:C}
I(a/b)=c\,e^{-\pi ia^2/(2x)}\Bigl[H_e(\zeta;q)\,H(-\tilde\zeta p;p^2)+H_o(\zeta;q)\,H(\tilde\zeta p;p^2)\Bigr],
\end{equation}
where $H(y;r)=\sum_{m\ge0}y^mr^{m^2/4}/(r;r)_m$ and $H_e$, $H_o$ are its even and odd parts in $y$. We write $H(y)=H(y;q)$ with $q^{1/4}=e^{\pi ix/2}$, and $\tH(y)=H(y;p^2)$ with $(p^2)^{1/4}=p^{1/2}$. By \cite[Lemma 11.1 and its proof]{I},
\begin{equation}\label{eq:W}
H(y;r)-H(ry;r)=y\,r^{1/4}H(r^{1/2}y;r),\qquad H_e(y)H_e(r^{1/2}y)-H_o(y)H_o(r^{1/2}y)=1 ;
\end{equation}
the second equation is $H(y)H(-r^{1/2}y)+H(-y)H(r^{1/2}y)=2$, written in even and odd parts.

\subsection{The six state integrals}
For $a\in\C$ let
\[
\Jc(a)=i\,P\,e^{-\pi ia}J(a/b),\qquad\Ic_0(a)=i\,P\,e^{-\pi ia}I(a/b),\qquad\Ic_1(a)=i\,P\,e^{-\pi ia}I\bigl((a-1)/b\bigr),
\]
so that \eqref{eq:Z} reads $F(z)=\Jc(a)-\cW(T)\,\Ic_1(a)+p\,T\,\cW(p^2T)\,\Ic_0(a)$. Replacing $a$ by $a+x$ replaces $z$ by $zq$ and $\tilde\zeta$ by $-\tilde\zeta$, and does not change $T$. The matrix of state integrals is
\begin{equation}\label{eq:S}
\bS(a,x)=\begin{pmatrix}1&\Jc(a)&\Jc(a+x)\\0&\Ic_0(a)&\Ic_0(a+x)\\0&\Ic_1(a)&\Ic_1(a+x)\end{pmatrix}.
\end{equation}

\subsection{Two frames and the Jacobi factor}
Let $\mu=q^{-3/4}\zeta^{-1}$. The \emph{frame of $q$-series} and the \emph{dual frame} are
\begin{equation}\label{eq:frames}
\begin{aligned}
\bJ(a;x)&=\begin{pmatrix}1&F(z)&F(zq)\\0&H(\zeta)&\mu\,H(\zeta q^{1/2})\\0&H(-\zeta)&-\mu\,H(-\zeta q^{1/2})\end{pmatrix},\\[4pt]
\bJt(a;x)&=\begin{pmatrix}1&p\,T\,\cW(p^2T)&-\cW(T)\\0&\tH_e(\tilde\zeta p^2)&\tilde\zeta^{-1}p^{-1/2}\,\tH_o(\tilde\zeta p)\\0&\tH_o(\tilde\zeta p^2)&\tilde\zeta^{-1}p^{-1/2}\,\tH_e(\tilde\zeta p)\end{pmatrix}.
\end{aligned}
\end{equation}
The entries of $\bJ$ are series in $q^{1/4}$ whose coefficients are Laurent polynomials in $\zeta$, and those of $\bJt$ are series in $p^{1/2}$ whose coefficients are Laurent polynomials in $\tilde\zeta$. By \eqref{eq:W},
\begin{equation}\label{eq:dets}
\det\bJ=-2\mu,\qquad\det\bJt=\tilde\zeta^{-1}p^{-1/2},
\end{equation}
and the lower block of $\bJt$ is the inverse of
\begin{equation}\label{eq:Mt}
\widetilde M=\begin{pmatrix}\tH_e(\tilde\zeta p)&-\tH_o(\tilde\zeta p)\\-\tilde\zeta p^{1/2}\,\tH_o(\tilde\zeta p^2)&\tilde\zeta p^{1/2}\,\tH_e(\tilde\zeta p^2)\end{pmatrix}.
\end{equation}
The \emph{Jacobi factor} is $\Delta(a,x)=\operatorname{diag}(1,\delta,\delta)$ with
\begin{equation}\label{eq:delta}
\delta(a,x)=i\,P\,c\;e^{-\pi ia-\pi ia^2/(2x)}=\frac{e^{\pi i/4}}{2b}\;q^{-5/24}\,p^{1/24}\;e^{-\pi ia-\pi ia^2/(2x)} .
\end{equation}
It carries the weight $\frac12$ (the factor $1/b$) and the Gaussian $e^{-\pi ia^2/(2x)}$, which is not a function of $z$ and $q$: it is the automorphy factor of a Jacobi form in the variable $a$, and it is kept out of the frames so that these contain $q$-series and $p$-series only.

\begin{remark}[In which sense these are frames]\label{rem:frames}
Let $\mathsf L$ be the operator $(\mathsf Ly)(a)=y(a)-zq\,y(a+x)-zq^2\,y(a+2x)$. From the series, $\mathsf LF=1$ for $y(a)=F(e^{2\pi ia})$. With $\chi(a)=e^{-\pi ia-\pi ia^2/(2x)}$, the functions $y_+(a)=\chi(a)H(\zeta)$ and $y_-(a)=\tilde\zeta\,\chi(a)H(-\zeta)$ satisfy $\mathsf Ly=0$, by the first equation of \eqref{eq:W} and $\chi(a+x)=\mu\,\chi(a)$. So $\operatorname{diag}(1,\chi,\tilde\zeta\chi)\,\bJ$ has the rows $(1,F(a),F(a+x))$ and $(0,y_\pm(a),y_\pm(a+x))$: it is a fundamental matrix of the inhomogeneous equation $\mathsf Ly=1$ in the shift $a\mapsto a+x$.
\end{remark}

\section{The matrix of state integrals}\label{sec:matrix}

\begin{theorem}\label{thm:matrix}
For $x\in\HH$ and every $a\in\C$,
\begin{equation}\label{eq:matrix}
\bJt(a;x)\,\bS(a,x)=\Delta(a,x)\,\bJ(a;x),\qquad\text{that is}\qquad\bS=\bJt^{\,-1}\,\Delta\,\bJ ,
\end{equation}
and
\begin{equation}\label{eq:detS}
\det\bS(a,x)=-\frac i{2x}\;q^{-7/6}\,p^{7/12}\;e^{-3\pi ia+\pi ia/x-\pi ia^2/x}.
\end{equation}
\end{theorem}

\begin{proof}
\emph{Rows 2 and 3.} By \eqref{eq:C}, written with $H=H_e+H_o$ on the left,
\[
I(a/b)=c\,e^{-\pi ia^2/(2x)}\bigl[H(\zeta)\,\tH_e(\tilde\zeta p)-H(-\zeta)\,\tH_o(\tilde\zeta p)\bigr].
\]
Under $a\mapsto a-1$ we have $\zeta\mapsto-\zeta$, $\tilde\zeta\mapsto\tilde\zeta\,p$ and $e^{-\pi ia^2/(2x)}\mapsto e^{-\pi ia^2/(2x)}\,\tilde\zeta\,p^{1/2}$; under $a\mapsto a+x$ we have $\zeta\mapsto\zeta q^{1/2}$, $\tilde\zeta\mapsto-\tilde\zeta$ and $e^{-\pi ia-\pi ia^2/(2x)}\mapsto\mu\,e^{-\pi ia-\pi ia^2/(2x)}$. Let $\rho_2=(H(\zeta),\mu H(\zeta q^{1/2}))$ and $\rho_3=(H(-\zeta),-\mu H(-\zeta q^{1/2}))$ be the last two entries of rows 2 and 3 of $\bJ$. The substitutions give
\begin{align*}
\bigl(\Ic_0(a),\Ic_0(a+x)\bigr)&=\delta\,\bigl[\tH_e(\tilde\zeta p)\,\rho_2-\tH_o(\tilde\zeta p)\,\rho_3\bigr],\\
\bigl(\Ic_1(a),\Ic_1(a+x)\bigr)&=\delta\,\tilde\zeta p^{1/2}\,\bigl[-\tH_o(\tilde\zeta p^2)\,\rho_2+\tH_e(\tilde\zeta p^2)\,\rho_3\bigr].
\end{align*}
So the lower $2\times2$ block of $\bS$ is $\delta\,\widetilde M$ times that of $\bJ$.

\emph{Row 1.} Formula \eqref{eq:Z} at $a$ and at $a+x$, where $T$ is the same, gives
\[
\bigl(1,\Jc(a),\Jc(a+x)\bigr)=\bigl(1,F(z),F(zq)\bigr)-p\,T\,\cW(p^2T)\cdot(\text{row 2 of }\bS)+\cW(T)\cdot(\text{row 3 of }\bS).
\]

\emph{Together.} With $v=(-p\,T\,\cW(p^2T),\ \cW(T))$,
\[
\bS=\begin{pmatrix}1&v\,\widetilde M\\0&\widetilde M\end{pmatrix}\Delta\,\bJ,
\]
and the inverse of the first factor is $\bJt$, by \eqref{eq:Mt}. The determinant is $\delta^2\det\bJ/\det\bJt=\delta^2\cdot(-2q^{-3/4}\zeta^{-1})\cdot\tilde\zeta p^{1/2}$, which is \eqref{eq:detS} by \eqref{eq:delta}.
\end{proof}

\begin{corollary}[The converse of the exact formula]\label{cor:converse}
$(1,\ p\,T\,\cW(p^2T),\ -\cW(T))=(1,F(z),F(zq))\;\bS(a,x)^{-1}$. With $d=\det\bS$,
\begin{align*}
\cW(T)&=\frac{[F(z)-\Jc(a)]\,\Ic_0(a+x)-[F(zq)-\Jc(a+x)]\,\Ic_0(a)}d,\\
p\,T\,\cW(p^2T)&=\frac{[F(z)-\Jc(a)]\,\Ic_1(a+x)-[F(zq)-\Jc(a+x)]\,\Ic_1(a)}d .
\end{align*}
So the series at the dual nome is recovered from $F$ at $z$ and $zq$ and the six state integrals.
\end{corollary}

\begin{proof}
The first row of $\bJt=\Delta\,\bJ\,\bS^{-1}$, and Cramer's rule.
\end{proof}

\begin{remark}\label{rem:shift}
(a) By $\mathsf LF=1$ and the first equation of \eqref{eq:W}, $\bJ(a+x;x)=\operatorname{diag}(1,\mu^{-1},-\mu^{-1})\,\bJ(a;x)\,\mathbf A(z)$ with the matrix $\mathbf A(z)$ below. Further $\bJt(a+x;x)=\operatorname{diag}(1,1,-1)\,\bJt(a;x)$, because $\tilde\zeta$ changes its sign and $T$ does not change, and $\delta(a+x,x)=\mu\,\delta(a,x)$. With Theorem \ref{thm:matrix},
\[
\bS(a+x,x)=\bS(a,x)\,\mathbf A(z),\qquad\mathbf A(z)=\begin{pmatrix}1&0&-1/(zq^2)\\0&0&1/(zq^2)\\0&1&-1/q\end{pmatrix}.
\]
So every row of $\bS$, as a function of $a$, satisfies $\mathsf Ly=1$ (the first row) or $\mathsf Ly=0$ (the others).
(b) The closest precedent for the frame $\bJ$ is the matrix $J_m(q)$ of \cite[(12)]{GGMW} for the figure-eight knot, which has the first column $(1,0,0)^{\!\top}$ and in its first row a solution of an inhomogeneous equation. For it, $J_\lambda(\tilde q)^{-1}\operatorname{diag}(\tau^{3/2},\tau^{1/2},\tau^{-1/2})\,J_\mu(q)$ extends to the cut plane and is a matrix of state integrals with a kernel, up to factors of automorphy \cite[(83), Theorem 10]{GGMW}. Here the diagonal matrix has the weight $\frac12$ and a Jacobi factor, and the two frames are different functions: $\bJ$ contains $F$ and $\bJt$ contains $\cW$.
\end{remark}

\section{Continuation in $x$}\label{sec:cont}

For $x\in\C\setminus(-\infty,0]$ let $b=x^{1/2}$ with $\re b>0$ and $\beta=\arg b\in(-\pi/2,\pi/2)$, and let $\Phi_b$ be Faddeev's function, defined for $\re b>0$ by Faddeev's integral \cite[(5.1), Lemma 5.1]{I}; for $x\in\HH$ it is the product above, and $\Phi_b=\Phi_{1/b}$. For $0<\delta_0<\pi/2$ let $L_{\delta_0}=e^{-i\delta_0}\R$.

\begin{lemma}\label{lem:line}
Let $0<\delta_0<\pi/2$ and let $K$ be a compact subset of $\{x\in\C\setminus(-\infty,0]:|\beta|<\pi/2-\delta_0\}$. There is $C$ such that for all $x\in K$ and $y=s\,e^{-i\delta_0}$,
\[
\Bigl|\frac1{\Phi_b(y)}\Bigr|\le C\quad(s\le0),\qquad\Bigl|\frac{e^{\pi iy^2}}{\Phi_b(y)}\Bigr|\le C\quad(s\ge0),\qquad\Bigl|\frac1{1+e^{2\pi y/b}}\Bigr|\le C\quad(s\in\R).
\]
\end{lemma}

\begin{proof}
\emph{Zeros and poles.} The zeros of $\Phi_b$ are among the points $-i[(m+\frac12)b+(n+\frac12)/b]$ and its poles among their negatives ($m,n\ge0$) \cite[Lemma 5.1]{I}, and the zeros of $1+e^{2\pi y/b}$ are $ib(n+\frac12)$, $n\in\Z$. Their arguments lie in $\pm\pi/2+[-|\beta|,|\beta|]$, and the line has the arguments $-\delta_0$ and $\pi-\delta_0$; for $|\beta|<\pi/2-\delta_0$ it meets none of them.

\emph{The second bound follows from the first}, applied to $\Phi_b$ and to $1/\Phi_b$: by the inversion relation $\Phi_b(y)\Phi_b(-y)=\Phi_b(0)^2e^{\pi iy^2}$, we have $e^{\pi iy^2}/\Phi_b(y)=\Phi_b(-y)/\Phi_b(0)^2$. So it suffices to bound $|\Phi_b(y)|$ and $1/|\Phi_b(y)|$ for $s\le0$, uniformly for $x$ in a neighbourhood of every point of the cut plane; the three cases below cover it.

\emph{The case $\im x>0$.} For $s\le0$, $\re(by)=|b|\,s\cos(\beta-\delta_0)\le0$ and $\re(y/b)=(s/|b|)\cos(\beta+\delta_0)\le0$. So in the product formula both exponentials have modulus at most $1$, and $|\Phi_b(y)|^{\pm1}\le(-|q|^{1/2};|q|)_\infty(-|p|;|p|^2)_\infty/\bigl((|q|^{1/2};|q|)_\infty(|p|;|p|^2)_\infty\bigr)$, which is locally bounded on $\HH$.

\emph{The case $\im x<0$.} $\Phi_b=\Phi_{1/b}$, $\im(1/x)>0$, and the hypotheses are symmetric under $b\mapsto1/b$.

\emph{Near a point $x_0>0$.} Let $w=2\pi by$ and let $N$ be the integer with $|\im w-2\pi N|\le\pi$, so $|N|\le|b|\,|s|+\frac12$. By the functional equation in the direction $i/b$, used $|N|$ times,
\[
\Phi_b(y)=\Phi_b(y-iN/b)\prod_{0\le j<|N|}\bigl(1+p^{\pm(2j+1)}e^{2\pi y/b}\bigr)^{\mp1},
\]
with the upper signs for $N>0$ and the lower ones for $N<0$. The first factor is the exponential of Faddeev's integral \cite[(5.1)]{I}, which in the variable $\sigma=\xi/(\pi b)$ is
\[
\int\frac{e^{-i(w-2\pi iN)\sigma}}{4\sigma\sinh(\pi\sigma)\sinh(\pi x\sigma)}\,d\sigma ,
\]
taken over the line $\im\sigma=c_0$ with a fixed $0<c_0<\min(1,\re(1/x))$; between this line and the original contour the integrand has no pole, since the zeros of the two hyperbolic sines other than $0$ are $ik$ and $ik/x$ with integers $k\ne0$. On this line $|e^{-i(w-2\pi iN)\sigma}|=e^{c_0\re w+\im(w-2\pi iN)\re\sigma}\le e^{\pi|\re\sigma|}$, because $\re w\le0$ and $|\im(w-2\pi iN)|\le\pi$, and $|\sigma\sinh(\pi\sigma)\sinh(\pi x\sigma)|\ge c'e^{\pi(1+\re x)|\re\sigma|}$ locally uniformly; so the integral is bounded. In the product,
\[
\bigl|p^{\pm(2j+1)}e^{2\pi y/b}\bigr|\le\exp\Bigl(-|s|\Bigl[\frac{2\pi\cos(\beta+\delta_0)}{|b|}-2\pi|b|\,|\im(1/x)|\Bigr]\Bigr).
\]
At $x_0$ the bracket is $2\pi\cos\delta_0/b_0>0$, (here $2j+1\le2|N|-1\le2|b|\,|s|$ was used), so in a neighbourhood of $x_0$ every such term is at most $e^{-\kappa_0|s|}$ with a $\kappa_0>0$. For $|s|\ge s_0$ the product of at most $|b|\,|s|+1$ factors $(1+\eta_j)^{\mp1}$ with $|\eta_j|\le e^{-\kappa_0|s|}\le\frac12$ is bounded above and below, because $\sum_j|\eta_j|\le(|b|\,|s|+1)\,e^{-\kappa_0|s|}$ is bounded. For $|s|\le s_0$ and $x$ in a compact neighbourhood of $x_0$, the function $\Phi_b(y)$ is continuous in $(x,y)$ on the closed segment of the line and has neither zeros nor poles there.

\emph{The kernel.} $1+e^{2\pi y/b}$ has no zero on the line and tends to $1$ and to $\infty$ at its two ends, locally uniformly in $x$.
\end{proof}

\begin{proposition}\label{prop:cont}
For every $u\in\C$, every $x\in\C\setminus(-\infty,0]$ and every $\delta_0$ with $0<\delta_0<\pi/2-|\beta|$, the integrals
\[
I(u)=\int_{L_{\delta_0}}\frac{e^{-\pi iy^2+2\pi uy}}{\Phi_b(y)}\,dy,\qquad J(u)=\int_{L_{\delta_0}}\frac{e^{-\pi iy^2+2\pi uy}}{\Phi_b(y)\,(1+e^{2\pi y/b})}\,dy
\]
converge absolutely, do not depend on $\delta_0$, and are holomorphic in $(u,x)$ on $\C\times(\C\setminus(-\infty,0])$. For $x\in\HH$ they are the integrals of Section \ref{sec:setting}. Hence $\bS(a,x)$ is holomorphic in $(a,x)$ for $x\in\C\setminus(-\infty,0]$; its determinant is given by \eqref{eq:detS} there, so $\bS$ is invertible.
\end{proposition}

\begin{proof}
On the line $|e^{-\pi iy^2}|=e^{-\pi s^2\sin2\delta_0}$. By Lemma \ref{lem:line} the integrands are at most $C\,e^{-\pi s^2\sin2\delta_0+2\pi|u|\,|s|}$, locally uniformly in $(u,x)$; for $s\ge0$ write $e^{-\pi iy^2}/\Phi_b(y)=e^{-2\pi iy^2}\cdot e^{\pi iy^2}/\Phi_b(y)$ and use the second bound of the lemma. For fixed $y$ on the line the integrands are holomorphic in $(u,x)$, because $\Phi_b(y)$ is holomorphic in $b$ on $\re b>0$ away from its zeros and poles. So the integrals are holomorphic. Two admissible lines bound two sectors without zeros or poles of the integrand, and the bounds hold uniformly for the lines between them; by Cauchy's theorem the integrals agree. Every $x$ of the cut plane has $|\beta|<\pi/2$, hence an admissible $\delta_0$. The identity \eqref{eq:detS} continues analytically from $\HH$, with $P$, $q^\alpha$, $p^\alpha$ given by their exponential formulas.
\end{proof}

\begin{remark}\label{rem:boundary}
The negative real axis is a boundary for this construction: as $\beta\to\pm\pi/2$ the zeros and poles of the integrand close in on the line from both sides. Theorem \ref{thm:boundary} shows that it is a boundary for $\bS$ itself.
\end{remark}

\section{The frame under $\sT$ and $\gamma$}\label{sec:Tgamma}

The group $\Gamma_0(2)/\{\pm1\}$ is generated by $\sT=\bigl(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\bigr)$ and $\gamma=\bigl(\begin{smallmatrix}1&0\\2&1\end{smallmatrix}\bigr)$. (The translation is written with a sans-serif letter, because $T$ is the number $p\,\tilde\zeta^2$ of Part I.) A matrix $g=\bigl(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\bigr)$ acts on pairs by $g\cdot(a,x)=\bigl(a/(Cx+D),\ (Ax+B)/(Cx+D)\bigr)$; for a pair $P=(a,x)$ we write $\bJ(P)=\bJ(a;x)$, $\bS(P)$, $\Delta(P)$, and $D_g=\{x\in\C:Cx+D\notin(-\infty,0]\}$.

\begin{theorem}\label{thm:Tgamma}
Let $x\in\HH$ and $a\in\C$.
\begin{itemize}
\item[(i)] $\bJ(a;x+1)=\Theta\,\bJ(a;x)$ with
\[
\Theta=\begin{pmatrix}1&0&0\\0&\frac{1+i}2&\frac{1-i}2\\0&\frac{1-i}2&\frac{1+i}2\end{pmatrix}.
\]
\item[(ii)] Let $x'=x/(1+2x)$ and $a'=a/(1+2x)$. Then
\[
\bJ(a';x')=\Lambda(a,x)\,\bJ(a;x)\,\Omega_\gamma(a,x),\qquad\Omega_\gamma(a,x)=\bS(a,x)^{-1}\,\bS(a',x'),
\]
with $\Lambda=\operatorname{diag}(1,\lambda,-\lambda)$ and
\[
\lambda(a,x)=\frac{\delta(a,x)}{\delta(a',x')}=(1+2x)^{-1/2}\;e^{\pi i/12}\;e^{-5\pi i\,xx'/6}\;e^{-\pi i(a-a')}\;e^{-\pi i\,aa'} .
\]
\item[(iii)] $\Omega_\gamma(a,x)$ is holomorphic in $(a,x)$ for $x\in\C\setminus(-\infty,0]$.
\end{itemize}
\end{theorem}

\begin{proof}
(i) $F$ does not change. In $H(\zeta)$ the factor $q^{m^2/4}$ is multiplied by $i^{m^2}$, which is $1$ for even and $i$ for odd $m$; so $H(\zeta)\mapsto H_e(\zeta)+iH_o(\zeta)=\frac{1+i}2H(\zeta)+\frac{1-i}2H(-\zeta)$. In the third column $q^{-3/4}\mapsto i\,q^{-3/4}$ and $q^{1/2}\mapsto-q^{1/2}$, and $i\,(H_e-iH_o)=\frac{1+i}2(H_e+H_o)-\frac{1-i}2(H_e-H_o)$ gives the same matrix.

(ii) $1/x'=1/x+2$ and $a'/x'=a/x$. So $p$, $\tilde\zeta$ and $T$ are the same at $(a',x')$ and at $(a,x)$, and $p^{1/2}$ changes its sign. Then $\tH(y)\mapsto\tH(-y)$, that is $\tH_e\mapsto\tH_e$ and $\tH_o\mapsto-\tH_o$, and from \eqref{eq:frames} $\bJt(a';x')=E\,\bJt(a;x)$ with $E=\operatorname{diag}(1,1,-1)$. Theorem \ref{thm:matrix} at both points gives
\[
\Delta(a',x')\,\bJ(a';x')\,\bS(a',x')^{-1}=E\,\Delta(a,x)\,\bJ(a;x)\,\bS(a,x)^{-1},
\]
which is the statement with $\Lambda=\Delta(a',x')^{-1}E\,\Delta(a,x)$. For $\lambda$: $b'/b=(1+2x)^{-1/2}$ with principal values, since $\arg x'=\arg x-\arg(1+2x)\in(0,\pi)$; and $x-x'=2xx'$, $1/x-1/x'=-2$, $a^2/x-a'^2/x'=2aa'$.

(iii) $x'\in(-\infty,0]$ exactly for $x\in(-\frac12,0]$, and $1+2x\ne0$ in the cut plane. So for $x\in\C\setminus(-\infty,0]$ both $(a,x)$ and $(a',x')$ are in the domain of Proposition \ref{prop:cont}, and $\bS(a,x)$ is invertible.
\end{proof}

In (ii) the frames exist for $x\in\HH$ only. Part (iii) is about the matrix $\Omega_\gamma$ alone, which is defined wherever the two matrices $\bS$ are; at real $x$ it has a meaning and the frames have none (see Remark \ref{rem:qmf}).

\begin{remark}\label{rem:group}
For every $g\in\Gamma_0(2)$ a word in $\sT$ and $\gamma$ gives a matrix $\Omega_g$ with $\bJ(g\cdot(a,x))=\Lambda_g\,\bJ(a;x)\,\Omega_g(a,x)$, where $\Lambda_g$ is elementary of the block form $\operatorname{diag}(1,2\times2)$ and $\Omega_g$ is a product of matrices $\bS^{\pm1}$ at points of the orbit. That this does not depend on the word, and where $\Omega_g$ is holomorphic, is the subject of the following sections.
\end{remark}

\section{Across the interval $(-\frac12,0)$}\label{sec:across}

By Theorem \ref{thm:Tgamma} the matrix $\Omega_\gamma$ continues from the upper half-plane through the positive real axis. In this section it is continued through the interval $(-\frac12,0)$ and through the point $0$. The cut that remains is $(-\infty,-\frac12]$, where $1+2x\le0$.

\subsection{The reflected matrix}
For $x\in\C\setminus[0,\infty)$ and $a\in\C$ let
\[
\bS^c(a,x)=\overline{\bS(-\bar a,-\bar x)} .
\]
It is holomorphic in $(a,x)$ and invertible, by Proposition \ref{prop:cont}.

\begin{proposition}\label{prop:refl}
For $x\in\HH$ and every $a\in\C$: $\ \bJt(-a;x)\,\bS^c(a,x)=\Delta(a,x)\,\bJ(a;x)$.
\end{proposition}

\begin{proof}
The point $(-\bar a,-\bar x)$ also has its second entry in $\HH$. We take the complex conjugate of Theorem \ref{thm:matrix} at this point. The entries of $\bJ$ are series in $q^{1/4}$ and $\zeta^{\pm1}$ with real coefficients, and $q^{1/4}$ and $\zeta$ at $(-\bar a,-\bar x)$ are the complex conjugates of their values at $(a,x)$; so $\overline{\bJ(-\bar a;-\bar x)}=\bJ(a;x)$. The entries of $\bJt$ are series in $p^{1/2}$ and $\tilde\zeta^{\pm1}$ with real coefficients; $p^{1/2}$ at $-\bar x$ is the conjugate of $p^{1/2}$ at $x$, and $\tilde\zeta$ at $(-\bar a,-\bar x)$ is the conjugate of $1/\tilde\zeta$ at $(a,x)$; so $\overline{\bJt(-\bar a;-\bar x)}=\bJt(-a;x)$. In \eqref{eq:delta} the conjugate of the exponential factors at $(-\bar a,-\bar x)$ is their value at $(a,x)$, and the conjugate of $e^{\pi i/4}/(-\bar x)^{1/2}$ is $e^{-\pi i/4}/(-x)^{1/2}=e^{\pi i/4}/x^{1/2}$, because $(-x)^{1/2}=-i\,x^{1/2}$ for $x\in\HH$. So $\overline{\delta(-\bar a,-\bar x)}=\delta(a,x)$.
\end{proof}

\subsection{One formula on the whole domain}

\begin{theorem}\label{thm:across}
Let $x\in\HH$, $a\in\C$, $x'=x/(1+2x)$ and $a'=a/(1+2x)$. Then
\begin{equation}\label{eq:across}
\Omega_\gamma(a,x)=\bS(a,x+1)^{-1}\;\bS^c(a',x'-1).
\end{equation}
The right side is holomorphic in $(a,x)$ for $x\in\C\setminus(-\infty,-\frac12]$.
\end{theorem}

\begin{proof}
Let $X_1=x+1$ and $X_2=x'-1=-(x+1)/(2x+1)$; both are in $\HH$. By Theorem \ref{thm:Tgamma} (i), $\bJ(a;X_1)=\Theta\,\bJ(a;x)$ and $\bJ(a';x')=\Theta\,\bJ(a';X_2)$. Theorem \ref{thm:matrix} at $(a,X_1)$ and Proposition \ref{prop:refl} at $(a',X_2)$ are
\[
\bJt(a;X_1)\,\bS(a,X_1)=\Delta(a,X_1)\,\bJ(a;X_1),\qquad\bJt(-a';X_2)\,\bS^c(a',X_2)=\Delta(a',X_2)\,\bJ(a';X_2).
\]
Now $-1/X_2=2-1/X_1$ and $-a'/X_2=a/X_1$. So $p$ and $\tilde\zeta$ are the same for $(-a',X_2)$ and for $(a,X_1)$, and $p^{1/2}$ changes its sign; as in the proof of Theorem \ref{thm:Tgamma}, $\bJt(-a';X_2)=E\,\bJt(a;X_1)$ with $E=\operatorname{diag}(1,1,-1)$. Together,
\[
\bJ(a';x')=\Theta\,\Delta(a',X_2)^{-1}E\,\Delta(a,X_1)\,\Theta\;\bJ(a;x)\;\bS(a,X_1)^{-1}\,\bS^c(a',X_2).
\]
\emph{The left factor.} Let $d=\delta(a,X_1)/\delta(a',X_2)$. The lower block of $\Theta$ is $\bigl(\begin{smallmatrix}\omega&\bar\omega\\\bar\omega&\omega\end{smallmatrix}\bigr)$ with $\omega=\frac{1+i}2$, and
\[
\begin{pmatrix}\omega&\bar\omega\\\bar\omega&\omega\end{pmatrix}\begin{pmatrix}d&0\\0&-d\end{pmatrix}\begin{pmatrix}\omega&\bar\omega\\\bar\omega&\omega\end{pmatrix}=d\,(\omega^2-\bar\omega^2)\begin{pmatrix}1&0\\0&-1\end{pmatrix}=i\,d\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
So the left factor is $\operatorname{diag}(1,id,-id)$. We show $id=\lambda(a,x)$. In \eqref{eq:delta}: $X_2=X_1w$ with $w=-1/(2x+1)\in\HH$, so $X_2^{1/2}/X_1^{1/2}=w^{1/2}=i\,(1+2x)^{-1/2}$ with principal values; $X_1-X_2=2(x+1)^2/(2x+1)=2xx'+2$; $1/X_1-1/X_2=2$; and $a^2/X_1-a'^2/X_2=2aa'$. Hence
\begin{align*}
d&=i\,(1+2x)^{-1/2}\;e^{-5\pi i(2xx'+2)/12}\;e^{-\pi i/12}\;e^{-\pi i(a-a')}\;e^{-\pi i\,aa'}\\
&=-i\,e^{\pi i/12}\,(1+2x)^{-1/2}\,e^{-5\pi i\,xx'/6}\,e^{-\pi i(a-a')}\,e^{-\pi i\,aa'},
\end{align*}
and $id=\lambda$. So $\bJ(a';x')=\Lambda\,\bJ(a;x)\,[\bS(a,X_1)^{-1}\bS^c(a',X_2)]$. This is the equation of Theorem \ref{thm:Tgamma} (ii), and $\Lambda\,\bJ$ is invertible; \eqref{eq:across} follows.

\emph{The domain.} $\bS(a,x+1)$ is holomorphic and invertible for $x\notin(-\infty,-1]$. $\bS^c(a',x'-1)$ is holomorphic for $x\ne-\frac12$ and $x'-1\notin[0,\infty)$, and $-(x+1)/(2x+1)\ge0$ exactly for $x\in[-1,-\frac12)$.
\end{proof}

The identity $w^{1/2}=i(1+2x)^{-1/2}$ of this proof holds for $x\in\HH$ only; below the real axis the principal values give $-i$. The proof uses it in the upper half-plane, and the two sides of \eqref{eq:across} are then continued.

\begin{corollary}\label{cor:across}
\begin{itemize}
\item[(i)] For every $a$ the function $\Omega_\gamma(a,\cdot)$ continues from $\HH$ to a holomorphic function on $\C\setminus(-\infty,-\frac12]$, jointly holomorphic in $(a,x)$.
\item[(ii)] On $\C\setminus(-\infty,0]$ it is $\bS(a,x)^{-1}\bS(a',x')$. On $\C\setminus\bigl((-\infty,-\frac12]\cup[0,\infty)\bigr)$ it is $\bS^c(a,x)^{-1}\bS^c(a',x')$. In particular, for real $-\frac12<x<0$,
\[
\Omega_\gamma(a,x)=\overline{\bS(-\bar a,-x)}^{\,-1}\;\overline{\bS\bigl(-\bar a',-x'\bigr)},\qquad-x>0,\quad-x'=\frac{-x}{1+2x}>0,
\]
and $\Omega_\gamma(a,0)=\bS(a,1)^{-1}\,\overline{\bS(-\bar a,1)}$.
\item[(iii)] For $\im x<0$: $\bS(a,x)^{-1}\bS(a',x')=\bS^c(a,x)^{-1}\bS^c(a',x')$.
\end{itemize}
\end{corollary}

\begin{proof}
For $x\in\HH$ we have $\bJ(a';x')=\Lambda\,\bJ(a;x)\,\bS^c(a,x)^{-1}\bS^c(a',x')$: this is the proof of Theorem \ref{thm:Tgamma} (ii) with Proposition \ref{prop:refl} in place of Theorem \ref{thm:matrix}, since $\bJt(-a';x')=E\,\bJt(-a;x)$. So the three expressions $\bS(a,x)^{-1}\bS(a',x')$, $\bS^c(a,x)^{-1}\bS^c(a',x')$ and \eqref{eq:across} agree on $\HH$. Each is holomorphic on a connected open set that contains $\HH$: the first on $\C\setminus(-\infty,0]$ (Theorem \ref{thm:Tgamma} (iii)); the second where $x\notin[0,\infty)$ and $x'\notin[0,\infty)$, $x\ne-\frac12$, and $x'\ge0$ exactly for $x\ge0$ or $x<-\frac12$; the third by Theorem \ref{thm:across}. The domain of the first is contained in that of the third, and the domain of the second meets that of the third in $\C\setminus\bigl((-\infty,-\frac12]\cup[0,\infty)\bigr)$; both sets are connected and contain $\HH$. So each of the first two expressions agrees with \eqref{eq:across} on its whole domain, which gives (i) and (ii). Both domains contain the lower half-plane, which gives (iii); note that their intersection $\C\setminus\R$ is not connected, so (iii) is obtained through \eqref{eq:across}. At $x=0$: $x'-1=-1$ and $a'=a$.
\end{proof}

\begin{remark}\label{rem:qmf}
(a) The first rows of Theorem \ref{thm:Tgamma} (ii) are
\[
\bigl(1,\ F(z';q'),\ F(z'q';q')\bigr)=\bigl(1,\ F(z;q),\ F(zq;q)\bigr)\;\Omega_\gamma(a,x)\qquad(x\in\HH),
\]
with $z'=e^{2\pi ia'}$ and $q'=e^{2\pi ix'}$. The matrix $\Omega_\gamma$ is not a $q$-series. At real $x$ the lower rows of the frames have no meaning, but $\Omega_\gamma$ is analytic on the real interval $(-\frac12,\infty)$.

(b) Neither $\bS(a,x)^{-1}\bS(a',x')$ nor $\bS^c(a,x)^{-1}\bS^c(a',x')$ is defined at $x=0$, the fixed point of $\gamma$: both use the inversion $x\mapsto-1/x$ at $x$ and at $x'$. Formula \eqref{eq:across} belongs to the word $\gamma=\sT\,\sigma\,\sT^2\,\sigma\,\sT$ with $\sigma=\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)$, which moves the two inversions to $x+1$ and $x'-1$.

(c) For $\gamma^{-1}$: $\Omega_{\gamma^{-1}}(a,x)=\Omega_\gamma(\gamma^{-1}(a,x))^{-1}$ is holomorphic for $x/(1-2x)\notin(-\infty,-\frac12]$, that is on $\C\setminus[\frac12,\infty)$. In both cases the domain is the set $D_g$ of Section \ref{sec:Tgamma}. The second formula of Corollary \ref{cor:across} (ii) is $\Omega_\gamma(a,x)=\overline{\Omega_{\gamma^{-1}}(-\bar a,-\bar x)}$, with the first formula for $\Omega_{\gamma^{-1}}$.
\end{remark}

\subsection{The lower half-plane}
For $\im x<0$ we have $|q|>1$ and $|p|>1$. Part (iii) of Corollary \ref{cor:across} has a second proof, which shows what is special there: for $|q|>1$ the shift equation has no solutions in Laurent series. It uses the shift $a\mapsto a+1$.

\begin{lemma}\label{lem:dualshift}
For $x\in\C\setminus(-\infty,0]$ and $a\in\C$,
\[
\bS(a+1,x)=\mathbf C(a,x)\,\bS(a,x),\qquad\mathbf C=\begin{pmatrix}1&-1&0\\0&p&-p/T\\0&-1&0\end{pmatrix},
\]
and $\bS(a+x,x)=\bS(a,x)\,\mathbf A(z)$. For $x\in\C\setminus[0,\infty)$,
\[
\bS^c(a+x,x)=\bS^c(a,x)\,\mathbf A(z),\qquad\bS^c(a+1,x)=\mathbf C^c(a,x)\,\bS^c(a,x),
\]
where $\mathbf C^c$ is the inverse of the matrix $\mathbf C$ with $p^4/T$ in place of $T$. The matrices $\mathbf C$ and $\mathbf C^c$ depend on $(a,x)$ through $p$ and $T$ only, and these are the same at $(a',x')$ and at $(a,x)$.
\end{lemma}

\begin{proof}
For $x\in\HH$: $\Jc(a+1)=\Jc(a)-\Ic_0(a)$, because the kernels of $J(u)$ and $J(u+1/b)$ add up to $1$; $\Ic_1(a+1)=-\Ic_0(a)$ from the definitions; and $\Ic_0(a+1)=p\,\Ic_0(a)-(p/T)\,\Ic_1(a)$, which is the first relation of \cite[Proposition 3.3]{I} at $u=(a-1)/b$, where $p^{-1}e^{2\pi iu/b}=T$. The number $T$ is the same at $a+x$, so the relations hold in both columns. Both sides are holomorphic on the cut plane (Proposition \ref{prop:cont}), and so is the relation with $\mathbf A$ of Remark \ref{rem:shift}. For $\bS^c$ take the conjugates at $(-\bar a,-\bar x)$: $\mathbf A$ has real coefficients in $z$ and $q$, whose values at $(-\bar a,-\bar x)$ are the conjugates of those at $(a,x)$. Further $\bS^c(a+1,x)=\overline{\bS(-\bar a-1,-\bar x)}=\overline{\mathbf C(-\bar a-1,-\bar x)}^{\,-1}\,\bS^c(a,x)$; the conjugate of $p$ at $-\bar x$ is $p$, and the conjugate of $T$ at $(-\bar a-1,-\bar x)$ is $p^3/\tilde\zeta^2=p^4/T$. Finally $1/x'=1/x+2$ and $a'/x'=a/x$.
\end{proof}

\begin{lemma}\label{lem:U0}
Let $|q|>1$ and $\kappa\in\C$. If $y(z)=\sum_{n\in\Z}c_nz^n$ converges on an annulus and
\[
y(z)-zq\,y(zq)-zq^2\,y(zq^2)=\kappa ,
\]
then $\kappa=0$ and $y=0$.
\end{lemma}

\begin{proof}
The equation is $c_n=q^n(1+q^n)\,c_{n-1}+\kappa\,\delta_{n,0}$. If $c_n\ne0$ for some $n\ge0$, then all later coefficients are different from $0$ and grow like $|q|^{n^2}$, and the series diverges for every $z\ne0$. Otherwise the equation at $n=0$ gives $c_{-1}=-\kappa/2$, and $c_{-m-1}=c_{-m}\,q^m/(1+q^{-m})$ for $m\ge1$. If $\kappa\ne0$ these grow like $|q|^{m^2/2}$, and the series diverges for every $z$. If $\kappa=0$ all coefficients vanish.
\end{proof}

\begin{lemma}\label{lem:U}
Let $|q|>1$. Let $\mathbf V(z)=\bigl(\begin{smallmatrix}1&v\\0&V\end{smallmatrix}\bigr)$, with a row $v$ of length $2$ and a $2\times2$ matrix $V$, have entries holomorphic on $\C\setminus\{0\}$, and let $\mathbf A(z)\,\mathbf V(zq)=\mathbf V(z)\,\mathbf A(z)$. Then $\mathbf V=1$.
\end{lemma}

\begin{proof}
Write $\mathbf A=\bigl(\begin{smallmatrix}1&\alpha\\0&A\end{smallmatrix}\bigr)$ with $\alpha=(0,-1/(zq^2))$ and $A=\bigl(\begin{smallmatrix}0&1/(zq^2)\\1&-1/q\end{smallmatrix}\bigr)$. The equation splits into
\[
A(z)\,V(zq)=V(z)\,A(z),\qquad v(zq)+\alpha(z)\,V(zq)=\alpha(z)+v(z)\,A(z).
\]
\emph{The block.} Let $V=\bigl(\begin{smallmatrix}g&u\\r&s\end{smallmatrix}\bigr)$. The four entries of the first equation are
\begin{align*}
&u(z)=r(zq)/(zq^2),\qquad s(z)=g(zq)-r(zq)/q,\\
&g(z)/(zq^2)-u(z)/q=s(zq)/(zq^2),\qquad r(z)/(zq^2)-s(z)/q=u(zq)-s(zq)/q .
\end{align*}
The first two give $r(z)=zq\,u(z/q)$ and $s(z)=g(zq)-zq\,u(z)$, and with them the last two become
\begin{align*}
g(z)-g(zq^2)&=zq\,u(z)-zq^2\,u(zq),\\
u(z/q)-q\,u(zq)&=g(zq)-g(zq^2)-zq\,u(z)+zq^2\,u(zq).
\end{align*}
For the coefficients of $g=\sum g_nz^n$ and $u=\sum u_nz^n$ these are
\[
g_n(1-q^{2n})=q\,(1-q^n)\,u_{n-1},\qquad u_n\,(q^{-n}-q^{n+1})=g_n\,q^n(1-q^n)-q\,(1-q^n)\,u_{n-1}.
\]
At $n=0$ the second one is $u_0(1-q)=0$, so $u_0=0$. For $n\ne0$ the first one is $g_n(1+q^n)=q\,u_{n-1}$, and inserted in the second it gives
\[
u_n=-\frac{q^{n+1}(1-q^n)}{(1+q^n)(1-q^{2n+1})}\;u_{n-1}\qquad(n\ne0).
\]
So $u_n=0$ for all $n\ge0$. For $n=-m\le-1$ the recursion runs downwards,
\[
u_{-m-1}=-\frac{(1+q^{-m})(1-q^{1-2m})\,q^{m-1}}{1-q^{-m}}\;u_{-m},
\]
with no vanishing factor; if $u_{-1}\ne0$ the coefficients grow like $|q|^{m^2/2}$, and $u$ diverges for every $z$. So $u=0$. Then $g_n=0$ for $n\ne0$, $r=0$ and $s=g_0$: $V=g_0\cdot1$ with a constant $g_0$.

\emph{The row.} With $V=g_0$ the second equation is $v(zq)=v(z)A(z)+(1-g_0)\,\alpha(z)$, that is $v_1(zq)=v_2(z)$ and $v_2(zq)=v_1(z)/(zq^2)-v_2(z)/q-(1-g_0)/(zq^2)$. Eliminating $v_2$,
\[
v_1(z)-zq\,v_1(zq)-zq^2\,v_1(zq^2)=1-g_0 .
\]
By Lemma \ref{lem:U0}, $g_0=1$ and $v_1=0$; then $v_2=0$.
\end{proof}

\begin{proposition}\label{prop:R}
For $x\in\C\setminus\R$ let $\mathbf R(a,x)=\bS^c(a,x)\,\bS(a,x)^{-1}$. For $\im x<0$ and every $a$: $\ \mathbf R(a',x')=\mathbf R(a,x)$. This is Corollary \ref{cor:across} (iii).
\end{proposition}

\begin{proof}[Proof with Lemma \ref{lem:U}]
Fix $x$ with $\im x<0$; then $\im x'<0$. All matrices below have the form $\bigl(\begin{smallmatrix}1&*\\0&*\end{smallmatrix}\bigr)$, are entire in $a$ and invertible. By Lemma \ref{lem:dualshift}, $\mathbf R(a+x,x)=\bS^c(a,x)\,\mathbf A\,\mathbf A^{-1}\,\bS(a,x)^{-1}=\mathbf R(a,x)$, and in the same way $\mathbf R(\cdot,x')$ has the period $x'$. Let
\[
\mathbf V(a)=\bS^c(a,x)^{-1}\;\mathbf R(a',x')\;\bS(a,x).
\]
\emph{$\mathbf V(a+1)=\mathbf V(a)$.} We have $(a+1)'=a'+1-2x'$. By the period $x'$ and Lemma \ref{lem:dualshift} at $x'$, $\mathbf R((a+1)',x')=\mathbf R(a'+1,x')=\mathbf C^c(a',x')\,\mathbf R(a',x')\,\mathbf C(a',x')^{-1}$, and $\mathbf C(a',x')=\mathbf C(a,x)$, $\mathbf C^c(a',x')=\mathbf C^c(a,x)$. With $\bS(a+1,x)=\mathbf C\,\bS(a,x)$ and $\bS^c(a+1,x)=\mathbf C^c\,\bS^c(a,x)$ the four factors cancel.

\emph{$\mathbf V(a+x)=\mathbf A(z)^{-1}\,\mathbf V(a)\,\mathbf A(z)$.} We have $(a+x)'=a'+x'$, so $\mathbf R((a+x)',x')=\mathbf R(a',x')$, and $\bS$, $\bS^c$ are multiplied by $\mathbf A(z)$ on the right.

So $\mathbf V$ is an entire function of $a$ with the period $1$, that is a holomorphic function of $z\in\C\setminus\{0\}$, with $\mathbf A(z)\mathbf V(zq)=\mathbf V(z)\mathbf A(z)$ and $|q|>1$. By Lemma \ref{lem:U}, $\mathbf V=1$.
\end{proof}

\begin{proposition}\label{prop:U}
Let $\im x<0$. If $y$ is an entire function of $a$ with
\[
y(a)-zq\,y(a+x)-zq^2\,y(a+2x)=1\qquad\text{and}\qquad y(a)-y(a+1)=\Ic_0(a),
\]
then $y=\Jc$.
\end{proposition}

\begin{proof}
$\Jc$ has both properties, by Lemma \ref{lem:dualshift}. The difference $y-\Jc$ is entire with the period $1$ and satisfies the homogeneous shift equation; as a Laurent series in $z$ it vanishes by Lemma \ref{lem:U0}.
\end{proof}

\begin{remark}\label{rem:lower}
(a) \emph{Where $|q|>1$ is used.} Only in Lemmas \ref{lem:U0} and \ref{lem:U}. For $x\in\HH$ the statement of Proposition \ref{prop:R} also holds, for another reason: there $\mathbf R=\bJt(-a;x)^{-1}\bJt(a;x)$ by Theorem \ref{thm:matrix} and Proposition \ref{prop:refl}, a function of $\tilde\zeta$ and $p^{1/2}$ in which the sign of $p^{1/2}$ cancels. Lemma \ref{lem:U} itself is false for $|q|<1$: by $\mathsf LF=1$ the matrix with the rows $(1,-F(z),-F(zq))$, $(0,2,0)$, $(0,0,2)$ satisfies its equation. Proposition \ref{prop:U} is false for $x\in\HH$ as well: there the homogeneous equation has the solution $\sum_{m\in\Z}\Ic_0(a+m)=F(z)+\check F(1/z)/(2z)$ with the period $1$ \cite[(3.3)]{I}, where $\check F(v)=\sum_{n\ge0}v^nq^{n^2+n}/(-q;q)_n$ and the sum over $m$ converges absolutely \cite[Proposition 3.2]{I}; adding a multiple of it to $\Jc$ changes neither equation.

(b) \emph{What the frames become.} $I(u)$ depends on $b$ through $\Phi_b=\Phi_{1/b}$ only, so \eqref{eq:C} at $1/x$ gives, for $\im x<0$,
\[
I(a/b)=c\,e^{-\pi ia^2/(2x)}\Bigl[H_e(\tilde\zeta;p^{-2})\,H(-\zeta q^{-1/2};q^{-1})+H_o(\tilde\zeta;p^{-2})\,H(\zeta q^{-1/2};q^{-1})\Bigr],
\]
with the fourth roots $p^{-1/2}$ and $q^{-1/4}$. So the lower block of $\bS$ is bilinear in series in $q^{-1}$ and $p^{-2}$. The first row is not of this kind: the series $F$ diverges for $|q|>1$, by Lemma \ref{lem:U0} the equation $\mathsf Ly=1$ has no other solution in Laurent series, and $\Jc$ is given by the integral, which Proposition \ref{prop:U} characterises.
\end{remark}

\section{The group $\Gamma_0(2)$}\label{sec:group}

\subsection{One level}
Let $\sigma=\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)$ and, for $m\in\Z$,
\[
\Sigma_m=\sigma\,\sT^{2m}\sigma=\begin{pmatrix}-1&0\\2m&-1\end{pmatrix},\qquad\Sigma_m\cdot(\alpha,\xi)=\Bigl(\frac\alpha{2m\xi-1},\ \frac{-\xi}{2m\xi-1}\Bigr).
\]

\begin{lemma}\label{lem:level}
Let $m\in\Z$, $P=(\alpha,\xi)$ with $\xi\in\HH$, and $P'=\Sigma_m\cdot P=(\alpha',\xi')$. Then
\[
\bJ(P')=\Delta(P')^{-1}E^m\,\Delta(P)\;\bJ(P)\;\bS(P)^{-1}\,\bS^c(P'),\qquad E=\operatorname{diag}(1,1,-1).
\]
The factor $\bS(P)^{-1}\bS^c(P')$ is holomorphic in $P$ where $\xi\notin(-\infty,0]$, $2m\xi\ne1$ and $\xi'\notin[0,\infty)$; for real $\xi$ this means $\xi>0$ and $2m\xi-1>0$.
\end{lemma}

\begin{proof}
$-1/\xi'=2m-1/\xi$ and $-\alpha'/\xi'=\alpha/\xi$. So $\tilde\zeta$ at $(-\alpha',\xi')$ is $\tilde\zeta$ at $(\alpha,\xi)$, and $p^{1/2}$ at $\xi'$ is $(-1)^m$ times $p^{1/2}$ at $\xi$; hence $\bJt(-\alpha';\xi')=E^m\,\bJt(\alpha;\xi)$, as in the proof of Theorem \ref{thm:Tgamma}. Proposition \ref{prop:refl} at $P'$ and Theorem \ref{thm:matrix} at $P$ give $\Delta(P')\,\bJ(P')\,\bS^c(P')^{-1}=\bJt(-\alpha';\xi')=E^m\,\Delta(P)\,\bJ(P)\,\bS(P)^{-1}$.
\end{proof}

\subsection{The word of an element}

\begin{lemma}\label{lem:word}
Let $g=\bigl(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\bigr)\in\Gamma_0(2)$ with $C>0$. Put
\begin{align*}
n&=\lfloor A/C\rfloor+1,& C_1&=nC-A,& D_1&=nD-B,\\
m&=\lceil C/(2C_1)\rceil,& C_2&=2mC_1-C,& D_2&=2mD_1-D,
\end{align*}
and $g'=\bigl(\begin{smallmatrix}C_1&D_1\\C_2&D_2\end{smallmatrix}\bigr)$. Then:
\begin{itemize}
\item[(i)] $0<C_1<C$, $m\ge1$, $0\le C_2<C$, $C_2$ is even, $g'\in\Gamma_0(2)$, and $g=\sT^n\,\Sigma_m\,g'$;
\item[(ii)] if $C_2=0$, then $g'=\sT^{D_1}$;
\item[(iii)] for real $x$ with $Cx+D>0$: $C_1x+D_1>0$ and $C_2x+D_2>0$;
\item[(iv)] for $P=g'\cdot(a,x)$ and $P'=\Sigma_m\cdot P$ the second entries are $\xi=(C_1x+D_1)/(C_2x+D_2)$ and $\xi'=-(C_1x+D_1)/(Cx+D)$.
\end{itemize}
Repeating this with $g'$ in place of $g$ until $C_2=0$ gives a word
\begin{equation}\label{eq:word}
g=\sT^{n_k}\,\Sigma_{m_k}\,\sT^{n_{k-1}}\cdots\Sigma_{m_1}\,\sT^{n_0}\qquad\text{with all }m_j\ge1 .
\end{equation}
\end{lemma}

\begin{proof}
$A$ is odd and prime to the even number $C\ge2$, so $A/C$ is not an integer and $0<C_1<C$. If $C_1\le C/2$, then $C_2<2C_1\le C$; if $C_1>C/2$, then $m=1$ and $C_2=2C_1-C<C$. Next $\Sigma_m\,g'=\bigl(\begin{smallmatrix}-C_1&-D_1\\2mC_1-C_2&2mD_1-D_2\end{smallmatrix}\bigr)=\bigl(\begin{smallmatrix}-C_1&-D_1\\C&D\end{smallmatrix}\bigr)$, and $\sT^n$ turns the first row into $(A,B)$. The determinants are $CD_1-DC_1=1$ and $C_1D_2-D_1C_2=1$. Hence $C_1x+D_1=(C_1(Cx+D)+1)/C$ and $C_2x+D_2=(C_2(C_1x+D_1)+1)/C_1$, which gives (iii). If $C_2=0$ the determinant gives $C_1=D_2=1$. The numbers in (iv) are read off from $g'$ and from $\sT^{-n}g=\bigl(\begin{smallmatrix}-C_1&-D_1\\C&D\end{smallmatrix}\bigr)$.
\end{proof}

For example $\gamma=\sT\,\Sigma_1\,\sT$, $\gamma^2=\sT\,\Sigma_1\,\sT^2\,\Sigma_1\,\sT$ and $\bigl(\begin{smallmatrix}3&2\\4&3\end{smallmatrix}\bigr)=\sT\,\Sigma_2\,\sT$.

\begin{theorem}\label{thm:group}
Let $g\in\Gamma_0(2)$ with $C>0$ and with the word \eqref{eq:word}. For $P=(a,x)$ put $P_1=\sT^{n_0}\cdot P$, $P_j'=\Sigma_{m_j}\cdot P_j$, $P_{j+1}=\sT^{n_j}\cdot P_j'$, and
\begin{align*}
\Omega_g(a,x)&=\bS(P_1)^{-1}\bS^c(P_1')\;\bS(P_2)^{-1}\bS^c(P_2')\cdots\bS(P_k)^{-1}\bS^c(P_k'),\\
\Lambda_g(a,x)&=\Theta^{\,n_k}\,L_k\,\Theta^{\,n_{k-1}}\cdots L_1\,\Theta^{\,n_0},\qquad L_j=\Delta(P_j')^{-1}E^{m_j}\Delta(P_j).
\end{align*}
\begin{itemize}
\item[(i)] For $x\in\HH$: $\ \bJ(g\cdot(a,x))=\Lambda_g(a,x)\,\bJ(a;x)\,\Omega_g(a,x)$. The matrix $\Lambda_g$ has the block form $\operatorname{diag}(1,*)$ with a $2\times2$ block of elementary functions.
\item[(ii)] $\Omega_g$ is holomorphic in $(a,x)$ for $x\in D_g=\C\setminus(-\infty,-D/C]$.
\item[(iii)] For $g$ with $C<0$ let $g^*=\bigl(\begin{smallmatrix}A&-B\\-C&D\end{smallmatrix}\bigr)$, $\Omega_g(a,x)=\overline{\Omega_{g^*}(-\bar a,-\bar x)}$ and $\Lambda_g(a,x)=\overline{\Lambda_{g^*}(-\bar a,-\bar x)}$. Then (i) holds for $g$, and $\Omega_g$ is holomorphic for $x\in D_g=\C\setminus[-D/C,\infty)$.
\end{itemize}
For $\gamma$ these are the matrices of Theorems \ref{thm:Tgamma} and \ref{thm:across}.
\end{theorem}

\begin{proof}
(i) By Theorem \ref{thm:Tgamma} (i), $\bJ(\sT^n\cdot Q)=\Theta^{\,n}\,\bJ(Q)$, and by Lemma \ref{lem:level}, $\bJ(P_j')=L_j\,\bJ(P_j)\,\bS(P_j)^{-1}\bS^c(P_j')$; all points are in $\C\times\HH$. Along the word the factors $\bS^{-1}\bS^c$ collect on the right and the elementary ones on the left.

(ii) For non-real $x$ the second entries of all $P_j$, $P_j'$ are non-real. Let $x$ be real with $Cx+D>0$. By Lemma \ref{lem:word} (iii), (iv), applied at every step of the word, all linear forms that occur are positive, so no denominator vanishes and at every level $\xi_j>0$ and $\xi_j'<0$; at the last step $g'=\sT^{D_1}$ and $\xi=x+D_1=C_1x+D_1>0$. So every factor is holomorphic near $x$, by Proposition \ref{prop:cont}.

(iii) $g^*\in\Gamma_0(2)$ has the lower left entry $-C>0$, and $g^*\cdot(-\bar a,-\bar x)=(-\bar a_g,-\bar x_g)$ for $(a_g,x_g)=g\cdot(a,x)$. Since $\overline{\bJ(-\bar a;-\bar x)}=\bJ(a;x)$ (proof of Proposition \ref{prop:refl}), the conjugate of (i) for $g^*$ at $(-\bar a,-\bar x)$ is (i) for $g$. The condition $-C(-\bar x)+D\notin(-\infty,0]$ is $Cx+D\notin(-\infty,0]$.

For $\gamma$ the word is $\sT\Sigma_1\sT$, $P_1=(a,x+1)$ and $P_1'=(a',x'-1)$; this is \eqref{eq:across}, and $\Lambda_\gamma=\Lambda$ was shown in the proof of Theorem \ref{thm:across}.
\end{proof}

\subsection{The cocycle}
The matrix $\Omega_g$ of Theorem \ref{thm:group} is defined by one word. That another word for the same element gives the same matrix is a statement about state integrals, and it does not follow from (i): if $\bJ(gP)=\Lambda\,\bJ(P)\,\Omega=\Lambda^\circ\,\bJ(P)\,\Omega^\circ$ for two words, then $\Lambda^{-1}\Lambda^\circ$ and $\Omega\,\Omega^{\circ-1}$ are conjugate under $\bJ(P)$, and nothing more follows. The proof below uses the lower half-plane, where the frames do not exist, and Lemma \ref{lem:U}.

For any integers $n_0,\dots,n_k$ and $m_1,\dots,m_k$ and the word $W=\sT^{n_k}\Sigma_{m_k}\cdots\Sigma_{m_1}\sT^{n_0}$ we define $\Omega_W$ and $\Lambda_W$ by the formulas of Theorem \ref{thm:group}; by its proof, $\bJ(g\cdot P)=\Lambda_W(P)\,\bJ(P)\,\Omega_W(P)$ for $x\in\HH$, where $g$ is the product of the word. If $W_1$, $W_2$ are words with the products $g_1$, $g_2$, then the concatenation $W_1W_2$ is a word (the two powers of $\sT$ in the middle are multiplied), and from the definitions
\begin{equation}\label{eq:concat}
\Omega_{W_1W_2}(P)=\Omega_{W_2}(P)\;\Omega_{W_1}(g_2\cdot P),\qquad\Lambda_{W_1W_2}(P)=\Lambda_{W_1}(g_2\cdot P)\;\Lambda_{W_2}(P).
\end{equation}
For $n\ge0$ let $\mathbf M_n(z;q)=\mathbf A(z)\,\mathbf A(zq)\cdots\mathbf A(zq^{n-1})$ and $\mathbf M_{-n}(z;q)=\mathbf M_n(zq^{-n};q)^{-1}$, where $\mathbf A(z)=\mathbf A(z;q)$ is the matrix of Remark \ref{rem:shift}. Then $\mathbf M_{n+n'}(z;q)=\mathbf M_n(z;q)\,\mathbf M_{n'}(zq^n;q)$ for all integers $n,n'$, and by Lemma \ref{lem:dualshift}
\begin{equation}\label{eq:Mn}
\bS(a+nx,x)=\bS(a,x)\,\mathbf M_n(z;q),\qquad\bS^c(a+nx,x)=\bS^c(a,x)\,\mathbf M_n(z;q)\qquad(n\in\Z).
\end{equation}

\begin{lemma}\label{lem:cov}
Let $W$ be a word with the product $g=\bigl(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\bigr)$, and let $r,s\in\Z$. Let $z_g=e^{2\pi ia/(Cx+D)}$ and $q_g=e^{2\pi i\,g\cdot x}$. Wherever all factors of $\Omega_W(a,x)$ are holomorphic in $x$,
\[
\Omega_W(a+r+sx,\,x)=\mathbf M_s(z;q)^{-1}\;\Omega_W(a,x)\;\mathbf M_{sD-rC}(z_g;q_g).
\]
\end{lemma}

\begin{proof}
\emph{A power of $\sT$.} $\Omega=1$, $C=0$, $D=1$, $z_g=z$ and $q_g=q$.

\emph{One level.} Let $W=\Sigma_m$, so $C=2m$, $D=-1$, $P'=(a',x')=(a/(2mx-1),\,x/(1-2mx))$ and $\Omega=\bS(P)^{-1}\bS^c(P')$. Since $x/(2mx-1)=-x'$, the shift $a\mapsto a+sx$ moves $a'$ to $a'-sx'$, and by \eqref{eq:Mn}, $\Omega\mapsto\mathbf M_s(z;q)^{-1}\,\Omega\,\mathbf M_{-s}(z';q')$. Since $1/(2mx-1)=-1-2mx'$, the shift $a\mapsto a+1$ moves $a'$ to $a'-1-2mx'$, and by Lemma \ref{lem:dualshift} and \eqref{eq:Mn}
\[
\Omega\mapsto\bS(P)^{-1}\;\mathbf C(a,x)^{-1}\;\mathbf C^c(a'-1,x')^{-1}\;\bS^c(P')\;\mathbf M_{-2m}(z';q').
\]
The matrix $\mathbf C$ depends on $p=e^{-\pi i/x}$ and $T=e^{\pi i(2a-1)/x}$, and $\mathbf C^c$ at a point is the inverse of $\mathbf C$ with $p^4/T$ in place of $T$. From $1/x'=1/x-2m$ and $a'/x'=-a/x$: the number $p$ is the same at $x'$, and $T$ at $(a'-1,x')$ is $e^{-\pi i(2a+3)/x}=p^4/T$. So $\mathbf C^c(a'-1,x')=\mathbf C(a,x)^{-1}$, the two middle factors cancel, and $\Omega(a+1)=\Omega(a)\,\mathbf M_{-2m}(z';q')$. The shift by $1$ multiplies $z'$ by $q'^{-2m}$. So using this relation $|r|$ times (or its inverse, for $r<0$) after the shift by $sx$, with the rule for $\mathbf M_{n+n'}$, gives the factor $\mathbf M_{-s-2mr}(z';q')$ on the right, which is the statement.

\emph{Concatenation.} Let the lemma hold for $W_1$ and $W_2$ with the products $g_1$, $g_2$, and let $g=g_1g_2$. The shift of $a$ by $r+sx$ moves the first entry $a/(C_2x+D_2)$ of $g_2\cdot P$ by $(r+sx)/(C_2x+D_2)=r_2+s_2\,x_2$, where $x_2=g_2\cdot x$, $r_2=rA_2-sB_2$ and $s_2=sD_2-rC_2$. In \eqref{eq:concat} the first factor gets $\mathbf M_s(z;q)^{-1}$ on the left and $\mathbf M_{s_2}(z_{g_2};q_{g_2})$ on the right; the second factor gets the inverse of that matrix on the left and $\mathbf M_{s_2D_1-r_2C_1}(z_g;q_g)$ on the right, and $s_2D_1-r_2C_1=s(D_1D_2+C_1B_2)-r(D_1C_2+C_1A_2)=sD-rC$.
\end{proof}

\begin{theorem}\label{thm:cocycle}
\begin{itemize}
\item[(i)] Let $W$ and $W^\circ$ be two words with the same product $g$, and let $U\subset\C$ be a connected open set on which all factors of $\Omega_W(a,\cdot)$ and of $\Omega_{W^\circ}(a,\cdot)$ are holomorphic and which contains a point with $\im x<0$. Then $\Omega_W=\Omega_{W^\circ}$ on $\C\times U$. If $U$ also meets $\HH$, then $\Lambda_W=\Lambda_{W^\circ}$ on $\C\times(U\cap\HH)$, and hence on $\C\times\HH$.
\item[(ii)] Let $g_1,g_2\in\Gamma_0(2)$ have positive lower left entries $C_1$, $C_2$, and let the lower left entry $C_{12}$ of $g_1g_2$ be positive. Then
\[
\Omega_{g_1g_2}(P)=\Omega_{g_2}(P)\;\Omega_{g_1}(g_2\cdot P)
\]
for all $a$ and all $x\in\C$ outside the real half-line $x\le\max(-D_2/C_2,\,-D_{12}/C_{12})$, and
\[
\Lambda_{g_1g_2}(P)=\Lambda_{g_1}(g_2\cdot P)\;\Lambda_{g_2}(P)\qquad(x\in\HH).
\]
\end{itemize}
\end{theorem}

\begin{proof}
(i) Let $Y(a,x)=\Omega_W(a,x)\,\Omega_{W^\circ}(a,x)^{-1}$ on $\C\times U$. It is holomorphic, entire in $a$, invertible, and of the form $\bigl(\begin{smallmatrix}1&*\\0&*\end{smallmatrix}\bigr)$. By Lemma \ref{lem:cov} the two matrices get the same factors, which depend on $g$ only, so $Y(a+r+sx,x)=\mathbf M_s(z;q)^{-1}\,Y(a,x)\,\mathbf M_s(z;q)$. Hence $Y$ has the period $1$ in $a$, and as a function of $z$ it satisfies $\mathbf A(z)\,Y(zq)=Y(z)\,\mathbf A(z)$. For $x\in U$ with $\im x<0$ we have $|q|>1$, and $Y=1$ by Lemma \ref{lem:U}. These $x$ form a non-empty open subset of the connected set $U$, so $Y=1$ on $\C\times U$. For $x\in U\cap\HH$ the two forms of $\bJ(g\cdot P)$ and the invertibility of $\bJ$ and $\Omega_W$ give $\Lambda_W=\Lambda_{W^\circ}$; both are holomorphic on $\C\times\HH$.

(ii) Let $W_1$, $W_2$ be the words \eqref{eq:word} of $g_1$, $g_2$ and $W^\circ$ that of $g_1g_2$. By \eqref{eq:concat} the right side is $\Omega_{W_1W_2}(P)$. Its factors and those of $\Omega_{g_1g_2}$ are holomorphic where $x\in D_{g_2}$, $g_2\cdot x\in D_{g_1}$ and $x\in D_{g_1g_2}$ (Theorem \ref{thm:group} (ii)). For real $x$ these are the conditions $C_2x+D_2>0$ and $C_{12}x+D_{12}>0$, because $C_1\,(g_2\cdot x)+D_1=(C_{12}x+D_{12})/(C_2x+D_2)$. So the set $U$ of these $x$ is the plane without the half-line of the statement; it is connected and contains both half-planes, and (i) applies.
\end{proof}

\begin{remark}\label{rem:cocycle}
(a) Part (ii) has content even when the word of $g_1g_2$ is not the concatenation. For example $\gamma=g_1g_2$ with $g_1=\bigl(\begin{smallmatrix}3&-2\\2&-1\end{smallmatrix}\bigr)=\sT^2\Sigma_1$ and $g_2=\bigl(\begin{smallmatrix}3&2\\4&3\end{smallmatrix}\bigr)=\sT\Sigma_2\sT$: the two words $\sT\Sigma_1\sT$ and $\sT^2\Sigma_1\sT\Sigma_2\sT$ give the same matrix $\Omega_\gamma$, a product of two and a product of four matrices of state integrals.

(b) By conjugation, (ii) holds for $g_1$, $g_2$, $g_1g_2$ with negative lower left entries. Pairs of mixed signs are treated in Corollary \ref{cor:rel}, with the second variable; they involve the element $-1$, which acts by $a\mapsto-a$ and whose matrix $\Omega_{-1}(a,x)=\bS(a,x)^{-1}\bS^c(-a,x)$ (the word $\Sigma_0$) is defined for non-real $x$ only, see Theorem \ref{thm:boundary} (iii).

(c) For the elements $\pm \sT^n$ with $C=0$: $\Omega_{\sT^n}=1$, and $D_{-\sT^n}$ is empty.
\end{remark}

\section{The exact domain, and the series at $x=0$}\label{sec:boundary}

\subsection{The negative real axis is a boundary}
Let $A(z;q)=\bigl(\begin{smallmatrix}0&1/(zq^2)\\1&-1/q\end{smallmatrix}\bigr)$ and $C_b(a,x)=\bigl(\begin{smallmatrix}p&-p/T\\-1&0\end{smallmatrix}\bigr)$ be the lower blocks of $\mathbf A$ and $\mathbf C$. The lower block $\mathcal B(a,x)$ of $\bS$ satisfies $\mathcal B(a+x)=\mathcal B(a)\,A(z;q)$ and $\mathcal B(a+1)=C_b(a,x)\,\mathcal B(a)$.

\begin{lemma}\label{lem:mono}
Let $x_0=-h/k$ with coprime integers $h,k\ge1$, and $q_0=e^{2\pi ix_0}$. There is no map $\widehat{\mathcal B}:\C\to GL_2(\C)$ with $\widehat{\mathcal B}(a+x_0)=\widehat{\mathcal B}(a)\,A(z;q_0)$ and $\widehat{\mathcal B}(a+1)=C_b(a,x_0)\,\widehat{\mathcal B}(a)$ for all $a$.
\end{lemma}

\begin{proof}
We have $kx_0=-h$. The first relation gives $\widehat{\mathcal B}(a-h)=\widehat{\mathcal B}(a)\,\mathcal A(z)$ with $\mathcal A(z)=A(z)A(zq_0)\cdots A(zq_0^{k-1})$. The second gives $\widehat{\mathcal B}(a-h)=\mathcal C(a)\,\widehat{\mathcal B}(a)$ with $\mathcal C(a)=C_b(a-h)^{-1}\cdots C_b(a-1)^{-1}$. So $\mathcal A(z)$ and $\mathcal C(a)$ are conjugate, and $\operatorname{tr}\mathcal A(z)=\operatorname{tr}\mathcal C(a)$ for all $a$.

\emph{$\operatorname{tr}\mathcal A$ is constant.} It is a polynomial in $1/z$. The entry $(1,1)$ of $A$ vanishes, so in a cyclic product of entries every use of the entry $(1,2)$, the only one that contains $1/z$, is preceded by a use of the entry $(2,1)$; hence the degree is at most $k/2$. Since $q_0^k=1$, $\mathcal A(zq_0)=A(z)^{-1}\mathcal A(z)A(z)$, so the trace does not change under $z\mapsto zq_0$; as $q_0$ is a primitive $k$-th root of unity, only powers $z^{-kj}$ occur. Together the trace is constant.

\emph{$\operatorname{tr}\mathcal C$ is not constant.} $C_b(a)^{-1}=\bigl(\begin{smallmatrix}0&-1\\-T/p&-T\end{smallmatrix}\bigr)$, and $T$ at $a-j$ is $T\,p^{2j}$. So the trace is a polynomial in $T=T(a)$ of degree at most $h$, and the coefficient of $T^h$ comes from the product of the entries $(2,2)$ alone: it is $(-1)^hp^{h(h+1)}\ne0$. And $T=e^{\pi i(2a-1)/x_0}$ is not constant in $a$.
\end{proof}

\begin{theorem}\label{thm:boundary}
\begin{itemize}
\item[(i)] Let $x_1<0$ and let $U$ be a disc around $x_1$ that does not contain $0$. There is no function holomorphic on $\C\times U$ that agrees with $\bS(a,x)$ for $\im x>0$, and none that agrees with it for $\im x<0$. The same holds for $\bS^c$ and $x_1>0$.
\item[(ii)] Let $x_1<-\frac12$ and let $U$ be a disc around $x_1$. There is no function holomorphic on $\C\times U$ that agrees with $\Omega_\gamma(a,x)$ on one side of the real axis. So $\C\setminus(-\infty,-\frac12]$ is the exact domain of $\Omega_\gamma$.
\item[(iii)] The same holds for $\Omega_{-1}(a,x)=\bS(a,x)^{-1}\bS^c(-a,x)$ at every real $x_1\ne0$.
\end{itemize}
\end{theorem}

\begin{proof}
(i) Suppose $\widehat\bS$ is such a function. The relations $\bS(a+x,x)=\bS(a,x)\mathbf A(z)$ and $\bS(a+1,x)=\mathbf C(a,x)\bS(a,x)$, the form $\bigl(\begin{smallmatrix}1&*\\0&*\end{smallmatrix}\bigr)$ and the formula \eqref{eq:detS} are identities between functions holomorphic on $\C\times U$ which hold on one side of the real axis, hence on $\C\times U$. The disc contains a rational number $x_0=-h/k$. The lower block of $\widehat\bS(\cdot,x_0)$ is invertible and satisfies both relations at $x_0$, against Lemma \ref{lem:mono}. For $\bS^c$ take conjugates.

(ii) On each side of the real axis near $x_1$, $\Omega_\gamma=\bS^c(a,x)^{-1}\bS^c(a',x')$ (Corollary \ref{cor:across}), and $\bS^c(a,x)$ is holomorphic and invertible near $x_1<0$. If $\Omega_\gamma$ continued, then $\bS^c(a',x')=\bS^c(a,x)\,\Omega_\gamma(a,x)$ would continue across $x_1$. The map $(a,x)\mapsto(a',x')$ is biholomorphic from $\C\times U$ onto $\C\times U'$ for a small disc $U$, linear in $a$, it maps each side of the real axis to itself, and $x_1'=x_1/(1+2x_1)>\frac12$. This contradicts (i).

(iii) For $x_1>0$ the matrix $\bS^c(-a,x)=\bS(a,x)\,\Omega_{-1}$ would continue across $x_1$; for $x_1<0$ the matrix $\bS(a,x)=\bS^c(-a,x)\,\Omega_{-1}^{-1}$ would.
\end{proof}

\begin{remark}\label{rem:boundary2}
(a) The statement is about continuation jointly in $a$. A continuation for one fixed value of $a$ is not excluded by this argument.

(b) At a positive rational $x_0=h/k$ the corresponding product is $C_b(a+h-1)\cdots C_b(a)$, in which $1/T$ stands off the diagonal, and its trace is constant by the argument for $\mathcal A$. So the two monodromies of the block are compatible at positive rationals, where the state integrals exist, and incompatible at negative ones.

(c) For other $g$ the corresponding statement for the half-line $Cx+D\le0$ is not proved here.
\end{remark}

\subsection{The perturbative series}
For $n\ge0$ the $n$-th term of $F(z;e^{2\pi ix})$ is $z^n\prod_{j=1}^n(e^{2\pi ijx}+e^{4\pi ijx})$. Its Taylor coefficient of $x^k$ at $x=0$ is $(2z)^n\pi_k(n)$ with a polynomial $\pi_k$ of degree $2k$; $\pi_0=1$. Let
\[
c_k(z)=\sum_{n\ge0}(2z)^n\,\pi_k(n)\quad(|z|<\tfrac12),\qquad\mathcal F(z;x)=\sum_{k\ge0}c_k(z)\,x^k .
\]
Each $c_k$ is a rational function of $z$ whose only pole is $z=\frac12$, and $c_0=1/(1-2z)$. The formal power series $\mathcal F(z;x)$ in $x$ is the perturbative series of $F$ at $q=1$: for $|z|<\frac12$ it is the asymptotic series of $F(z;e^{2\pi ix})$ for $x\to0$ in the closed upper half-plane (proof of Proposition \ref{prop:pert}), and for other $z$ its coefficients are defined by continuation.

\begin{proposition}\label{prop:pert}
Let $\Omega_{ij}(a,x)$ be the Taylor series at $x=0$ of the entries of $\Omega_\gamma(a,x)$, which exist by Corollary \ref{cor:across}. For every $a$ with $z=e^{2\pi ia}\ne\frac12$, as formal power series in $x$,
\begin{align*}
\mathcal F(z';x')&=\Omega_{12}+\mathcal F(z;x)\,\Omega_{22}+\mathcal F(zq;x)\,\Omega_{32},\\
\mathcal F(z'q';x')&=\Omega_{13}+\mathcal F(z;x)\,\Omega_{23}+\mathcal F(zq;x)\,\Omega_{33},
\end{align*}
where $x'=x/(1+2x)$, $z'=z\,e^{-4\pi iax/(1+2x)}$, and $\mathcal F(zq;x)$, $\mathcal F(z'q';x')$ are $\mathcal F$ with $z\,e^{2\pi ix}$, $z'e^{2\pi ix'}$ in place of $z$, expanded in $x$. At order $0$:
\[
(1-2z)\,\Omega_{12}(a,0)=1-\Omega_{22}(a,0)-\Omega_{32}(a,0),\qquad(1-2z)\,\Omega_{13}(a,0)=1-\Omega_{23}(a,0)-\Omega_{33}(a,0).
\]
\end{proposition}

\begin{proof}
Let $|z|<\frac12$. For $\im x\ge0$ we have $|q|\le1$, and the $n$-th term of $F$ and each of its derivatives in $x$ of order $k$ is at most $C_k\,n^{2k}(2|z|)^n$. So $x\mapsto F(z;e^{2\pi ix})$ is smooth on the closed upper half-plane near $0$, and its Taylor series at $0$ is $\mathcal F(z;x)$. The same holds for $F(zq;q)$, and for $F(z';q')$, $F(z'q';q')$, because $x'$ stays in the closed upper half-plane and $z'\to z$. The first row of Theorem \ref{thm:Tgamma} (ii) is $(1,F(z';q'),F(z'q';q'))=(1,F(z;q),F(zq;q))\,\Omega_\gamma(a,x)$ for $x\in\HH$, and $\Omega_\gamma$ is holomorphic at $0$. Comparing the expansions for $x\to0$ in $\HH$ gives the two identities for $|z|<\frac12$. The coefficients of every power of $x$ on both sides are meromorphic in $a$: they are built from the $c_k$ and their derivatives, which are rational in $z$, from polynomials in $a$, and from the Taylor coefficients of $\Omega_\gamma$, which are entire in $a$. So the identities hold for all $a$ with $z\ne\frac12$.
\end{proof}

\begin{remark}\label{rem:pert}
The series $\mathcal F(z;x)$ is not expected to converge; whether it does is not used. The proposition says that the combination $\mathcal F(z';x')-\mathcal F(z;x)\,\Omega_{22}-\mathcal F(zq;x)\,\Omega_{32}$ of formal series is the convergent series $\Omega_{12}$. This is the form in which quantum modularity is usually stated at a rational point; here it is at the fixed point $0$ of $\gamma$, with the Jacobi variable, which the transformation moves: the left side has $\mathcal F$ at $z'\ne z$. By the identities at order $0$ the first row of $\Omega_\gamma(a,0)=\bS(a,1)^{-1}\,\overline{\bS(-\bar a,1)}$ is determined by its lower block. For knots, the statement that the matrix of perturbative series is transformed by the cocycle is the refined quantum modularity conjecture of \cite[Section 4.5]{GZ}. Here it is a theorem at the point $0$, because $\Omega_\gamma$ is holomorphic there and $F$ has an asymptotic expansion for $|z|<\frac12$; at the other rational points we have not studied it.
\end{remark}

\section{The second variable}\label{sec:second}

The dual series $\cW$ of the exact formula is not $F$ at another point. Both are values of one function of two variables, and with the second variable the inversion $x\mapsto-1/x$ maps the family to itself. In this section the exact formula is proved for the whole family; the next section draws the consequences for the modular group. In this section and the next the letter $y$ is the second variable, and the variable of integration is called $s$.

\subsection{The family}
For $|q|<1$ let
\[
\fF(z,y;q)=\sum_{n\ge0}z^n\,q^{n(n+1)/2}\,(y;q)_n ,
\]
an entire function of $z$ and $y$. Then $F(z;q)=\fF(z,-q;q)$ and $\cW(T;p)=\fF(-T,p;p^2)$. From $(y;q)_n=(y;q)_{n-1}(1-yq^{n-1})$,
\begin{equation}\label{eq:Ly}
\fF(z,y;q)-zq\,\fF(zq,y;q)+zqy\,\fF(zq^2,y;q)=1 .
\end{equation}
A \emph{point} is a triple $P=(a,c_0,x)$ with $a,c_0\in\C$ and $x\in\HH$ (later $x\in\C\setminus(-\infty,0]$). We put
\[
a_0=a-\tfrac12,\qquad\kappa=c_0+\tfrac x2,\qquad a_1=a-c_0,
\]
\[
z=e^{2\pi ia},\qquad y=-q\,e^{2\pi ic_0}=-q^{1/2}e^{2\pi i\kappa},\qquad\tilde w=e^{2\pi ic_0/x},\qquad T=e^{\pi i(2a-1)/x}=p\,\tilde\zeta^2 .
\]
For $c_0=0$ this is the setting of the earlier sections, with $y=-q$ and $\tilde w=1$. For $n\in\Z$ let
\[
t_n=z^n\,q^{n(n+1)/2}\,(y;q)_n,\qquad(y;q)_n=\begin{cases}\prod_{0\le j<n}(1-yq^j)&(n\ge0),\\[2pt]\prod_{n\le j<0}(1-yq^j)^{-1}&(n<0);\end{cases}
\]
for $|q|<1$ this is $(y;q)_\infty/(yq^n;q)_\infty$. Let
\begin{equation}\label{eq:nu}
\nu(P)=\frac{i\,\Phi_b(i\kappa/b)}{b\,q^{1/8}}\;e^{-\pi ia}\;e^{\pi ic_0^2/x-2\pi iac_0/x},\qquad\Phi_b(i\kappa/b)=\frac{(y;q)_\infty}{(p\tilde w;p^2)_\infty}.
\end{equation}
For $c_0=0$, $\nu=iPe^{-\pi ia}$. As a function of $\kappa$, $\Phi_b(i\kappa/b)$ has its poles at $\kappa=(m+\frac12)x+n+\frac12$, where $y=q^{m+1}$, and its zeros at $\kappa=-(m+\frac12)x-n-\frac12$, where $y=q^{-m}$ ($m,n\ge0$).

\subsection{Lines and the kernel integral}
The kernel $1/(1+e^{2\pi s/b}/\tilde w)$ has the poles
\[
s_n=i\,(\kappa+nx)/b\qquad(n\in\Z),
\]
on one line of the direction $ib$, and $e^{2\pi s_n/b}=-\tilde w$, $e^{2\pi bs_n}=-y\,q^{n-1/2}$. The poles of $1/\Phi_b$ are among the points $-c_b-imb-in/b$ with $m,n\ge0$, where $c_b=i(b+1/b)/2$. For $0<\delta<\pi/2-|\beta|$ the \emph{height} of a point over the direction $\delta$ is $h(s)=\im(s\,e^{i\delta})$, and for real $h_0$ the line of height $h_0$ is $L=i\,e^{-i\delta}h_0+e^{-i\delta}\R$. We have $h(ib)=|b|\cos(\beta+\delta)>0$ and $h(i/b)=\cos(\delta-\beta)/|b|>0$. So the heights of the kernel poles increase with $n$, and all poles of $1/\Phi_b$ have a height at most $h(-c_b)$. The line is \emph{admissible for the strip $k$} ($k\in\Z$) if
\[
\max\bigl(h(s_{k-1}),\,h(-c_b)\bigr)<h_0<h(s_k) .
\]
Over such a line let
\begin{equation}\label{eq:Jk}
J_k(v)=\int_L\frac{e^{-\pi is^2+2\pi vs}}{\Phi_b(s)\,\bigl(1+e^{2\pi s/b}/\tilde w\bigr)}\,ds\qquad(v\in\C).
\end{equation}
For $c_0=0$ the line $L$ of Section \ref{sec:setting} is admissible for the strip $0$, and $J_0=J$. Let
\[
\Xi(x)=-\frac{x+1}2+\operatorname{cone}(ib,\,-1,\,-x),
\]
the closed convex cone spanned by the three directions, moved to the apex $-(x+1)/2$; it is a closed sector of an opening less than $\pi$. At the apex $y=1$, and $\Xi(x)$ contains all zeros of $\Phi_b(i\kappa/b)$.

\begin{lemma}\label{lem:lines}
Let $x\in\C\setminus(-\infty,0]$.
\begin{itemize}
\item[(i)] A line admissible for the strip $k$ exists if and only if $\kappa+kx\notin\Xi(x)$.
\item[(ii)] A direction that is admissible for $k$ is admissible for $k+1$. So the open sets $\mathcal A_k=\{\kappa:\kappa+kx\notin\Xi(x)\}$ increase with $k$, and their union is $\C$.
\item[(iii)] The integral \eqref{eq:Jk} converges absolutely and does not depend on the admissible line. It is holomorphic in $(v,\kappa,x)$ on the open set where $\kappa+kx\notin\Xi(x)$.
\item[(iv)] For $k<k'$ and $\kappa\in\mathcal A_k$: $\ J_k(v)-J_{k'}(v)=2\pi i\sum_{k\le n<k'}\Res_{s=s_n}$. For $v=a_1/b$ the residue at $s_n$, times $2\pi i$, is $t_n/\nu(P)$.
\end{itemize}
\end{lemma}

The proof uses bounds on lines that do not pass through $0$.

\begin{lemma}\label{lem:shifted}
Let $\mathcal K$ be a compact set of triples $(x,\delta,s_*)$ with $x\in\C\setminus(-\infty,0]$, $0<\delta<\pi/2-|\beta|$ and $s_*\in\C$, such that for every triple the line $s_*+e^{-i\delta}\R$ contains no zero of $\Phi_b$. Then there is $C$ such that for all triples and $s=s_*+r\,e^{-i\delta}$
\[
\Bigl|\frac1{\Phi_b(s)}\Bigr|\le C\quad(r\le0),\qquad\Bigl|\frac{e^{\pi is^2}}{\Phi_b(s)}\Bigr|\le C\quad(r\ge0).
\]
If in addition $\tilde w$ runs through a compact subset of $\C\setminus\{0\}$ and the lines contain no point with $e^{2\pi s/b}=-\tilde w$, then also $|1/(1+e^{2\pi s/b}/\tilde w)|\le C$ on them.
\end{lemma}

\begin{proof}
This is the proof of Lemma \ref{lem:line} with the following changes. On the line,
\begin{equation}\label{eq:onaline}
|e^{2\pi bs}|=e^{2\pi\re(bs_*)}\,e^{2\pi|b|\cos(\beta-\delta)\,r},\qquad|e^{2\pi s/b}|=e^{2\pi\re(s_*/b)}\,e^{2\pi\cos(\beta+\delta)\,r/|b|}.
\end{equation}
By the inversion relation the second bound follows from a bound for $|\Phi_b|$ on the half $r\le0$ of the line $-s_*+e^{-i\delta}\R$, which contains no pole of $\Phi_b$. So it suffices to bound $|\Phi_b|^{\pm1}$ on the half $r\le0$ of a line without zeros, respectively without poles.

\emph{The far part for $\im x\ne0$.} Let $\im x>0$. By \eqref{eq:onaline} there is $r_1$, the same for all triples, with $|e^{2\pi bs}|\le\frac12$ and $|e^{2\pi s/b}|\le\frac12$ for $r\le-r_1$. Then every factor of the two products is $1+\eta$ with $|\eta|\le\frac12|q|^{n+1/2}$ or $|\eta|\le\frac12|p|^{2n+1}$, which bounds $|\Phi_b|^{\pm1}$ locally uniformly. For $\im x<0$ use $\Phi_b=\Phi_{1/b}$.

\emph{The far part near a point $x_0>0$.} With $w=2\pi bs$ and $N$ as in the proof of Lemma \ref{lem:line} we now have $\re w\le A_1$ for $r\le0$, with a constant $A_1$, and $|N|\le|b|(|s_*|+|r|)+\frac12$. On the line $\im\sigma=c_0'$ of Faddeev's integral, $|e^{-i(w-2\pi iN)\sigma}|\le e^{c_0'A_1}e^{\pi|\re\sigma|}$, so the integral is bounded as before. In the product every term is at most $M\,e^{-\epsilon_0|r|}$ in absolute value, with a constant factor $M$ and the positive constant $\epsilon_0$ that was called $\kappa_0$ there, and for $M\,e^{-\epsilon_0|r|}\le\frac12$ the product of at most $|b|(|s_*|+|r|)+1$ factors and its inverse are bounded.

\emph{The near part.} On the remaining compact set of points $(x,s)$ the function $\Phi_b(s)$ is meromorphic in $s$ and holomorphic in $b$, without zeros, respectively without poles; so $1/\Phi_b$, respectively $\Phi_b$, is bounded there. (A shifted line may pass through a point where the numerator and the denominator of the product formula vanish together; such a point is neither a zero nor a pole of $\Phi_b$. This is why the near part is treated by continuity.)

\emph{The kernel.} By \eqref{eq:onaline}, $|e^{2\pi s/b}/\tilde w|$ tends to $0$ for $r\to-\infty$ and to $\infty$ for $r\to+\infty$, uniformly; in between the function is continuous on a compact set without poles.
\end{proof}

\begin{proof}[Proof of Lemma \ref{lem:lines}]
(i) Since $h(s_{k-1})<h(s_k)$, a line exists if and only if $h(s_k)>h(-c_b)$ for some $\delta$. Now $s_k+c_b=(i/b)\,u$ with $u=\kappa+kx+(x+1)/2$, so $h(s_k)-h(-c_b)=\re(e^{i(\delta-\beta)}u)/|b|$. The angle $\theta=\delta-\beta$ runs through the interval $(-\beta,\ \pi/2-|\beta|-\beta)$. The set of $u$ with $\re(e^{i\theta}u)\le0$ for all these $\theta$ consists of $0$ and of the $u$ with $\arg u\in[\pi/2+\beta,\ \pi+\beta+|\beta|]$. For $\beta\ge0$ this is the cone between $ib$ and $-x$, which contains $-1$; for $\beta<0$ it is the cone between $ib$ and $-1$, which contains $-x$.

(ii) $h(s_{k+1})>h(s_k)$ for every direction. The direction of $x$ is not in the closed cone, so $\kappa+kx\notin\Xi(x)$ for large $k$.

(iii) On an admissible line the integrand is at most $C\,e^{-\pi\sin(2\delta)r^2+C'|r|}$ by Lemma \ref{lem:shifted}, as in the proof of Proposition \ref{prop:cont}; the same line is admissible in a neighbourhood of a given $(\kappa,x)$, which gives the holomorphy. Two admissible lines of the same direction have no pole between them. For two directions $\delta$, $\delta'$ turn the line about a point of the line of kernel poles just below $s_k$: no kernel pole is crossed, because the line of kernel poles is transversal to every admissible direction, and $\im(e^{i\delta''}(s_k+c_b))>0$ at $\delta$ and $\delta'$ implies the same for $\delta''$ between them, so no pole of $1/\Phi_b$ is crossed. The bounds of Lemma \ref{lem:shifted} hold uniformly for the lines swept.

(iv) The first statement is Cauchy's theorem. At $s_n$ the kernel has the residue $-b/(2\pi)$. By the functional equation $\Phi_b(s+ib)=\Phi_b(s)/(1+q^{1/2}e^{2\pi bs})$ \cite[Lemma 5.1]{I} and $q^{1/2}e^{2\pi bs_j}=-yq^j$, we have $\Phi_b(s_n)=\Phi_b(s_0)/(y;q)_n$ for all $n\in\Z$, and $s_0=i\kappa/b$. With $v=a_1/b$,
\[
-\pi is_n^2+2\pi vs_n=\frac{\pi i\kappa^2}x+\frac{2\pi ia_1\kappa}x+2\pi in\bigl(a+\tfrac x2\bigr)+\pi in^2x ,
\]
and $\kappa^2+2a_1\kappa=-c_0^2+2ac_0+ax+x^2/4$. So $e^{-\pi is_n^2+2\pi vs_n}=e^{-\pi ic_0^2/x+2\pi iac_0/x}\,e^{\pi ia}\,q^{1/8}\,z^nq^{n(n+1)/2}$, and $2\pi i$ times the residue is $t_n/\nu(P)$ by \eqref{eq:nu}.
\end{proof}

\subsection{The exact formula for the family}

\begin{theorem}\label{thm:Y}
Let $x\in\HH$, $a\in\C$, $\kappa\in\C$ and $k\in\Z$ with $\kappa+kx\notin\Xi(x)$. Then
\begin{equation}\label{eq:Y}
\begin{aligned}
\sum_{n\ge k}z^n\,q^{n(n+1)/2}\,(y;q)_n=\nu(P)\Bigl[J_k(a_1/b)&-\tilde w\,I\bigl((a_1-1)/b\bigr)\,\fF(-T,\tilde wp;p^2)\\
&+\tilde w\,p\,T\,I(a_1/b)\,\fF(-p^2T,\tilde wp;p^2)\Bigr].
\end{aligned}
\end{equation}
For $k=0$ the left side is $\fF(z,y;q)$. For $k<0$ the left side has poles at $y=q,\dots,q^{-k}$, and \eqref{eq:Y} is an identity of meromorphic functions of $\kappa$.
\end{theorem}

For $c_0=0$ and $k=0$ this is \eqref{eq:Z}. The dual series are $\fF(\tilde Z,\tilde Y;p^2)$ and $\fF(\tilde Zp^2,\tilde Y;p^2)$ with $\tilde Z=-T=-e^{2\pi ia_0/x}$ and $\tilde Y=\tilde wp=-(p^2)^{1/2}e^{2\pi i\kappa/x}$: the same family at the point $(a_0/x,\kappa/x,-1/x)$ in the coordinates $(a_0,\kappa,x)$.

\begin{proof}
\emph{Step 1: $k=0$ and $c_0$ near $0$.} Choose $\varepsilon>0$ with $e^{2\pi|\re x|\varepsilon}|q|^{1/2}<1$, and let $|\im(c_0/x)|<\varepsilon$ and $c_0$ be so small that the line $L$ through $0$ is admissible for the strip $0$. The kernel poles have $\re(s_n/b)=-\im(c_0/x)$, and $|\tilde w|=e^{-2\pi\im(c_0/x)}$. The upper route in the proof of \cite[Proposition 3.2]{I} applies with the kernel $1/(1+e^{2\pi s/b}/\tilde w)$ in place of $1/(1+e^{2\pi s/b})$: the path $L'$ of that proof lies to the right of the line of kernel poles; the closing segments are taken at $\im(s/b)=N+\arg(\tilde w)/(2\pi)$, where $e^{2\pi s/b}/\tilde w>0$; and on $L'$ the kernel is $\sum_{j\ge1}(-1)^{j-1}\tilde w^j\,e^{-2\pi js/b}$ with $|e^{2\pi s/b}/\tilde w|\ge e^{2\pi(\varepsilon+\im(c_0/x))}>1$. With Lemma \ref{lem:lines} (iv) for the residues this gives
\begin{equation}\label{eq:upY}
J_0(v)=\frac{\fF(z,y;q)}{\nu(P)}-G(\tilde w),\qquad G(w):=\sum_{j\ge1}(-w)^j\,I(v-j/b),\qquad v=a_1/b .
\end{equation}
\emph{Step 2: the sum $G$.} Let $I_m=I(v+m/b)$ and $T_1=p\,e^{2\pi iv/b}$. By \cite[Proposition 3.3]{I} at $u=v+(m-1)/b$, $I_{m-1}=T_1\,p^{-2m}(I_m+I_{m+1}/p)$. Inserting this for $m=-j$ into $G(w)=-wI_{-1}+\sum_{j\ge1}(-w)^{j+1}I_{-j-1}$ gives
\[
G(w)=-w\,I_{-1}+w^2\,p\,T_1\,I_0-w\,T_1\,(1-wp)\,G(wp^2).
\]
The $I(v-j/b)$ decay like $|p|^{j^2/2}$ for $j\to\infty$ by \eqref{eq:C}, so $G$ is entire, $G(wp^{2k})\to0$, and iteration gives
\[
G(w)=-w\,I_{-1}\sum_{k\ge0}(-wT_1)^k\,p^{k^2+k}\,(wp;p^2)_k+w^2\,p\,T_1\,I_0\sum_{k\ge0}(-wT_1p^2)^k\,p^{k^2+k}\,(wp;p^2)_k .
\]
The two sums are $\fF(-wT_1,wp;p^2)$ and $\fF(-wT_1p^2,wp;p^2)$, and for $w=\tilde w$ we have $\tilde w\,T_1=T$. With \eqref{eq:upY} this is \eqref{eq:Y} for $k=0$ and these $c_0$.

\emph{Step 3: all $\kappa\in\mathcal A_0$.} For fixed $x$ and $a$ both sides of \eqref{eq:Y} with $k=0$ are meromorphic functions of $\kappa$ on $\mathcal A_0=\C\setminus\Xi(x)$: the left side is entire, $J_0$ is holomorphic there by Lemma \ref{lem:lines} (iii), the other integrals and the dual series are entire in $\kappa$, and $\nu$ is meromorphic. The set $\mathcal A_0$ is the complement of a closed convex sector, hence connected, and the two sides agree on the open set of Step 1.

\emph{Step 4: all $k$.} By Lemma \ref{lem:lines} (iv) the right sides for $k$ and for $0$ differ by the sum of the $t_n$ with $n$ between, on the smaller of $\mathcal A_0$, $\mathcal A_k$; for $k>0$ continue in $\kappa$ over $\mathcal A_k$.
\end{proof}

A line between $s_{k-1}$ and $s_k$ sees the terms $n\ge k$ of the series, which are the residues above it. All points $\kappa=\theta x$ with $\theta>-\frac12$, where $y=-q^{\theta+1/2}$, and the points $\kappa=0$, $\frac12$, $\frac x2$ lie outside $\Xi(x)$ for every $x$.

\begin{proposition}\label{prop:M}
For $P=(a,c_0,x)$ with $x\in\C\setminus(-\infty,0]$ let $\nu(P)$ be given by \eqref{eq:nu} (the first formula), and
\begin{gather*}
\Ic_0(P)=\nu(P)\,I(a_1/b),\qquad\Ic_1(P)=\nu(P)\,I\bigl((a_1-1)/b\bigr),\\
\Jc(P)=\nu(P)\,J_k(a_1/b)+\sum_{0\le n<k}t_n\qquad(\kappa\in\mathcal A_k,\ k\ge0).
\end{gather*}
\begin{itemize}
\item[(i)] These definitions of $\Jc$ agree where two of them apply. The three functions are meromorphic in $(a,\kappa,x)\in\C\times\C\times(\C\setminus(-\infty,0])$ and entire in $a$; their poles are at most those of $\Phi_b(i\kappa/b)$, that is $\kappa=(m+\frac12)x+n+\frac12$ with $m,n\ge0$.
\item[(ii)] For $x\in\HH$ and all $(a,\kappa)$:
\[
\fF(z,y;q)=\Jc(P)-\tilde w\,\fF(-T,\tilde wp;p^2)\,\Ic_1(P)+\tilde w\,p\,T\,\fF(-p^2T,\tilde wp;p^2)\,\Ic_0(P).
\]
\end{itemize}
\end{proposition}

\begin{proof}
(i) The definitions agree on overlaps by Lemma \ref{lem:lines} (iv), the $t_n$ with $n\ge0$ are polynomials in $y$, and every $\kappa$ lies in some $\mathcal A_k$ by Lemma \ref{lem:lines} (ii). $J_k$ and $I$ are holomorphic by Lemma \ref{lem:lines} (iii) and Proposition \ref{prop:cont}, and entire in $v$; $\Phi_b(i\kappa/b)$ is meromorphic in $(\kappa,x)$ with the poles named \cite[Lemma 5.1]{I}. (ii) is Theorem \ref{thm:Y} with $k\ge0$.
\end{proof}

\section{One frame and the full modular group}\label{sec:full}

With the second variable the dual frame of Section \ref{sec:setting} is the frame itself at another point, and the inversion and the translation act on one frame. The two generators, as maps of points, are written $\sS$ and $\sT$; on the points with $c_0=0$ the map $\sT$ is the translation of Section \ref{sec:Tgamma}. The letter $T$ stands for the number $e^{\pi i(2a-1)/x}$, as before.

\subsection{The frame, the action and the matrix of state integrals}
For a point $P=(a,c_0,x)$ with $x\in\HH$ let $\zeta_1=e^{\pi ia_1}$, $\mu=e^{-2\pi ic_0}q^{-3/4}/\zeta_1$, and
\[
\bJ(P)=\begin{pmatrix}1&\fF(z,y;q)&\fF(zq,y;q)\\0&H(\zeta_1)&\mu\,H(\zeta_1q^{1/2})\\0&H(-\zeta_1)&-\mu\,H(-\zeta_1q^{1/2})\end{pmatrix},\qquad\det\bJ(P)=-2\mu .
\]
For $c_0=0$ this is $\bJ(a;x)$. In the coordinates $(a_0,\kappa,x)$ let
\[
\sS\cdot(a_0,\kappa,x)=\Bigl(\frac{a_0}x,\ \frac\kappa x,\ -\frac1x\Bigr),\qquad\sT\cdot(a_0,\kappa,x)=\bigl(a_0,\ \kappa+\tfrac12,\ x+1\bigr),
\]
that is $\sS\cdot(a,c_0,x)=\bigl((a-\frac12)/x+\frac12,\ (c_0+\frac12)/x+\frac12,\ -1/x\bigr)$ and $\sT\cdot(a,c_0,x)=(a,c_0,x+1)$. The map $\sS$ sends $(z,y,q)$ to $(-T,\ \tilde wp,\ p^2)$, and $\sT$ does not change $(z,y,q)$. Let $\sigma_x$ be the shift $a\mapsto a+x$, which changes neither $T$ nor $\tilde w$. With the functions of Proposition \ref{prop:M} let
\[
\bS_y(P)=\begin{pmatrix}1&\Jc(P)&\Jc(\sigma_xP)\\0&\Ic_0(P)&\Ic_0(\sigma_xP)\\0&\Ic_1(P)&\Ic_1(\sigma_xP)\end{pmatrix},\qquad R=\begin{pmatrix}1&0&0\\0&0&-\tilde w\\0&\tilde w\,p\,T&0\end{pmatrix},\qquad W(P)=R(P)\,\bS_y(P),
\]
and, with $\tilde\zeta_1=e^{\pi ia_1/x}$ and the constant $c$ of Section \ref{sec:setting},
\[
k=-\frac1{2\,\tilde w\,p^{1/2}\,\tilde\zeta_1},\qquad\delta_y=\nu(P)\,c\,e^{-\pi ia_1^2/(2x)},\qquad\Lambda_\sS(P)=\begin{pmatrix}1&0&0\\0&\rho&\rho\\0&-\rho&\rho\end{pmatrix},\quad\rho=\frac{\delta_y}{2k}.
\]

\begin{theorem}\label{thm:frame}
\begin{itemize}
\item[(i)] For $x\in\HH$ and all $(a,\kappa)\in\C^2$: $\ \bJ(\sS\cdot P)=\Lambda_\sS(P)\,\bJ(P)\,W(P)^{-1}$.
\item[(ii)] For $x\in\HH$: $\ \bJ(\sT\cdot P)=\Theta\,\bJ(P)$, with the constant matrix $\Theta$ of Theorem \ref{thm:Tgamma}.
\item[(iii)] $W$ is meromorphic in $(a,\kappa,x)$ on $\C\times\C\times(\C\setminus(-\infty,0])$, with poles at most at the poles of $\nu(P)$. Its determinant is $\nu(P)^2$ times an exponential function, and $W^{-1}$ is meromorphic with poles at most at the zeros of $\nu(P)$. These sets do not depend on $a$.
\end{itemize}
\end{theorem}

\begin{proof}
(i) \emph{Rows 2 and 3 of $\bS_y$.} Let $\varrho=\nu(P)/(iPe^{-\pi ia_1})$. Then $\Ic_0(P)=\varrho$ times the function $\Ic_0$ of Section \ref{sec:setting} at $a_1$, and the same for $\Ic_1$; further $\nu(\sigma_xP)/\nu(P)=q^{-1/2}e^{-2\pi ic_0}$. So the lower block of $\bS_y(P)$ is $\varrho$ times the lower block of $\bS(a_1,x)$ times $\operatorname{diag}(1,e^{-2\pi ic_0})$. By the proof of Theorem \ref{thm:matrix} at $a_1$ it is $\delta_y\,\widetilde M(a_1)$ times the lower block of $\bJ(P)$; the factor $e^{-2\pi ic_0}$ is the one in $\mu$, and $\varrho\,\delta(a_1,x)=\delta_y$.

\emph{Row 1.} Proposition \ref{prop:M} (ii) at $P$ and at $\sigma_xP$, with $\fF_1=\fF(-T,\tilde wp;p^2)$ and $\fF_2=\fF(-p^2T,\tilde wp;p^2)$:
\[
\bigl(1,\Jc(P),\Jc(\sigma_xP)\bigr)=\bigl(1,\fF(z),\fF(zq)\bigr)+\tilde w\,\fF_1\cdot(\text{row 3})-\tilde w\,p\,T\,\fF_2\cdot(\text{row 2}).
\]
\emph{Together,} as in Theorem \ref{thm:matrix}: $\bJt_y\,\bS_y=\operatorname{diag}(1,\delta_y,\delta_y)\,\bJ(P)$, where $\bJt_y$ has the first row $(1,\ \tilde wpT\,\fF_2,\ -\tilde w\,\fF_1)$ and the lower block $\widetilde M(a_1)^{-1}$.

\emph{The matrix $\bJt_y$ is the frame at $\sS\cdot P$.} At $\sS\cdot P$ the nome is $p^2$, the first row of the frame is $(1,\fF_1,\fF_2)$, the number $a_1$ is $(a_1-1)/x$, so $\zeta_1$ becomes $\tilde\zeta_1p$, and $\mu$ becomes $\tilde\mu=-p^{-3/2}/(\tilde w\tilde\zeta_1)$. Multiplying $\bJ(\sS\cdot P)$ by $R$ from the right gives the first row of $\bJt_y$ and the rows $(0,\ \pm\tilde\mu\tilde wpT\,\tH(\pm\tilde\zeta_1p^2),\ -\tilde w\,\tH(\pm\tilde\zeta_1p))$. Half their difference and half their sum are $(0,\ \tilde\mu\tilde wpT\,\tH_e(\tilde\zeta_1p^2),\ -\tilde w\,\tH_o(\tilde\zeta_1p))$ and the same with $e$, $o$ exchanged. Since $T=p\,\tilde w\,\tilde\zeta_1^2$, we have $\tilde\mu\,p\,T=-p^{1/2}\tilde\zeta_1$, and these two rows are $-\tilde wp^{1/2}\tilde\zeta_1=1/(2k)$ times the rows of $\widetilde M(a_1)^{-1}$, see \eqref{eq:frames}. With $K=\bigl(\begin{smallmatrix}1&0&0\\0&k&-k\\0&k&k\end{smallmatrix}\bigr)$ this is $K\,\bJ(\sS\cdot P)\,R=\bJt_y$. Hence $K\,\bJ(\sS\cdot P)\,W(P)=\operatorname{diag}(1,\delta_y,\delta_y)\,\bJ(P)$, and $\Lambda_\sS=K^{-1}\operatorname{diag}(1,\delta_y,\delta_y)$.

(ii) As in Theorem \ref{thm:Tgamma} (i): $z$, $y$ and $\zeta_1$ do not change, and the factors $i^{m^2}$ act on $H$ and on $q^{-3/4}$ as there.

(iii) The first statement is Proposition \ref{prop:M} (i). From the proof of (i), $\det W=\det R\cdot\delta_y^2\cdot\det\bJ(P)/\det\widetilde M(a_1)^{-1}=\tilde w^2pT\cdot\delta_y^2\cdot(-2\mu)\,\tilde\zeta_1p^{1/2}$ for $x\in\HH$, and this continues to the cut plane. If $\nu$ has a pole of order $k$ at a point (the order can be greater than $1$ at real rational $x$, where two of the points $(m+\frac12)x+n+\frac12$ can coincide), then the entries of $W$ have poles of order at most $k$ there, those of the adjoint matrix of order at most $2k$, and $\det W$ has a pole of order exactly $2k$; so $W^{-1}$ is regular there.
\end{proof}

\begin{corollary}\label{cor:action}
\begin{itemize}
\item[(i)] $\sS^2\cdot(a_0,\kappa,x)=(-a_0,-\kappa,x)$, that is $(z,y)\mapsto(1/z,\,q/y)$, and $\sS^4=1$.
\item[(ii)] $(\sT\sS\sT)(\sS\sT)=\tau_1\tau_x^{-1}\,\sS$, where $\tau_1:\kappa\mapsto\kappa+1$ and $\tau_x:\kappa\mapsto\kappa+x$. So $\sS$ and $\sT$ act on $x$ as $SL_2(\Z)$, and the relation $(\sT\sigma\sT)(\sigma\sT)=\sigma$ between the matrices holds on points up to a shift of $\kappa$ by the lattice $\Z+\Z x$. The shift $\tau_1$ does not change $y$, and $\tau_x$ replaces $y$ by $yq$.
\item[(iii)] The points $\kappa=\frac x2$, $\kappa=\frac12$ and $\kappa=0$, where $y=-q$, $y=q^{1/2}$ and $y=-q^{1/2}$, are permuted: $\sS$ exchanges the first two (up to the lattice) and fixes the third, $\sT$ fixes the first and exchanges the other two.
\end{itemize}
\end{corollary}

\begin{proof}
Direct computation with the two maps. For (ii): $(\sT\sS\sT)(\sS\sT)\cdot(a_0,\kappa,x)=(a_0/x,\ (\kappa+1)/x+1,\ -1/x)$. For (iii): $\sS$ maps $\kappa=\frac x2$ to $\frac12$ and $\kappa=\frac12$ to $\frac1{2x}=-\frac12\cdot(-\frac1x)$, which is the first type up to the lattice at the image point; $\sT$ maps $\frac x2$ to $\frac{x+1}2$ and $0$ to $\frac12$.
\end{proof}

So the three kinds of series that occurred in Sections \ref{sec:setting} to \ref{sec:boundary}, namely $F$ (at $y=-q$), $\cW$ (at $y=q^{1/2}$ for the dual nome) and its image under the translation, are three points of one family, permuted like the three even theta characteristics; the group $\Gamma_0(2)$ of those sections is the stabiliser of the first.

\subsection{Words}

\begin{lemma}\label{lem:word2}
Let $g=\bigl(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\bigr)\in SL_2(\Z)$ with $C>0$, and $x_0=-D/C$. Let $n=\lceil A/C\rceil$ and $g'=\bigl(\begin{smallmatrix}C&D\\nC-A&nD-B\end{smallmatrix}\bigr)$. Then $g=\sT^n\,\sigma\,g'$ with $\sigma=\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)$, $g'\in SL_2(\Z)$, $0\le nC-A<C$, both rows of $g'$, as linear forms in $x$, are positive for $x>x_0$, and if $nC-A=0$ then $g'=\sT^D$. Repeating this gives a word $g=\sT^{n_k}\sigma \sT^{n_{k-1}}\sigma\cdots\sigma \sT^{n_0}$, and for the partial products $g_j=\sT^{n_{j-1}}\sigma\cdots\sigma \sT^{n_0}$ ($1\le j\le k$) both rows are positive linear forms for $x>x_0$; in particular $g_j\cdot x>0$ for real $x>x_0$.
\end{lemma}

\begin{proof}
$\sigma g'=\bigl(\begin{smallmatrix}-(nC-A)&-(nD-B)\\C&D\end{smallmatrix}\bigr)$, and $\sT^n$ adds $n$ times the second row to the first. $\det g'=AD-BC$. The first row of $g'$ is $Cx+D$. The second is $n(Cx+D)-(Ax+B)$; at $x_0$ it equals $-(Ax_0+B)=1/C>0$, and its slope $nC-A$ is $\ge0$. If the slope is $0$, then $C(nD-B)=1$. Otherwise the lower form of $g'$ vanishes at a point $x_0'<x_0$, and the statement for $g'$ holds on the larger ray $x>x_0'$.
\end{proof}

\begin{theorem}\label{thm:words2}
Let $g\in SL_2(\Z)$ with $C>0$ and the word of Lemma \ref{lem:word2}. For a point $P$ let $P_1=\sT^{n_0}\cdot P$, $P_{j+1}=\sT^{n_j}\sS\cdot P_j$, $\hat g\cdot P=\sT^{n_k}\sS\cdot P_k$, and
\[
\Omega_{\hat g}(P)=W(P_1)^{-1}\,W(P_2)^{-1}\cdots W(P_k)^{-1},\qquad\Lambda_{\hat g}(P)=\Theta^{\,n_k}\,\Lambda_\sS(P_k)\,\Theta^{\,n_{k-1}}\cdots\Lambda_\sS(P_1)\,\Theta^{\,n_0}.
\]
\begin{itemize}
\item[(i)] For $x\in\HH$ and all $(a,\kappa)$: $\ \bJ(\hat g\cdot P)=\Lambda_{\hat g}(P)\,\bJ(P)\,\Omega_{\hat g}(P)$.
\item[(ii)] $\Omega_{\hat g}$ and $\Omega_{\hat g}^{-1}$ are meromorphic in $(a,\kappa,x)$ on $\C\times\C\times D_g$. The poles of $\Omega_{\hat g}$ are at most at the zeros, and those of $\Omega_{\hat g}^{-1}$ at most at the poles, of the functions $\nu(P_j)$; they do not depend on $a$, and for a point with $\kappa=\theta x+\theta'$, $\theta,\theta'$ real, they lie at real $x$.
\end{itemize}
\end{theorem}

\begin{proof}
(i) Induction along the word with Theorem \ref{thm:frame} (i), (ii). (ii) The second entry of $P_j$ is $g_j\cdot x$, a real M\"obius map of $x$. It maps non-real $x$ to non-real points, and by Lemma \ref{lem:word2} it maps real $x>-D/C$ to positive numbers, and its pole is at most $-D/C$. So $x\mapsto P_j$ is holomorphic on $D_g$ with values in the cut plane, and Theorem \ref{thm:frame} (iii) applies. The $\kappa$-coordinate of $P_j$ is $(\kappa+r_jx+r_j')/(C_jx+D_j)$ with $r_j,r_j'\in\frac12\Z$ and the lower row $(C_j,D_j)$ of $g_j$; a zero or pole of $\nu(P_j)$ is a solution of $\kappa_j=\pm\bigl((m+\frac12)\,g_j\cdot x+n+\frac12\bigr)$, which for $\kappa=\theta x+\theta'$ is an equation in $x$ with real coefficients of degree at most $1$.
\end{proof}

For $\gamma$ the word is $\sT\sS\sT^2\sS\sT$, the word of Theorem \ref{thm:across}; but the two products of matrices are different, $W(P_1)^{-1}W(P_2)^{-1}$ here and $\bS(P_1)^{-1}\bS^c(P_1')$ there. In Sections \ref{sec:across} and \ref{sec:group} only the matrix $\bS$ of the type $y=-q$ was used, and every second inversion had to be written through the reflected matrix. Here $W$ exists at every point.

\subsection{Lattice shifts, the inverse of $W$, and the cocycle}
The relations of the modular group hold on points only up to shifts of $\kappa$ by the lattice $\Z+\Z x$ (Corollary \ref{cor:action}), so the cocycle law holds up to matrices that belong to these shifts. They are rational. For integers $m,n,r,s$ let
\begin{gather*}
\lambda_{m,n;r,s}:\ (a_0,\kappa,x)\mapsto(a_0+m+nx,\ \kappa+r+sx,\ x),\\
\sigma_1=\lambda_{1,0;0,0},\qquad\sigma_x=\lambda_{0,1;0,0},\qquad\tau_1=\lambda_{0,0;1,0},\qquad\tau_x=\lambda_{0,0;0,1}.
\end{gather*}
Then $\sS\,\lambda_{m,n;r,s}=\lambda_{n,-m;s,-r}\,\sS$ and $\sT\,\lambda_{m,n;r,s}=\lambda_{m-n,n;r-s,s}\,\sT$. The shifts $\sigma_1$, $\tau_1$ do not change $(z,y,q)$; $\sigma_x$ replaces $z$ by $zq$, and $\tau_x$ replaces $y$ by $yq$. Let
\[
\mathbf A_y(P)=\begin{pmatrix}1&0&\frac1{zqy}\\[2pt]0&0&-\frac1{zqy}\\[2pt]0&1&\frac1y\end{pmatrix},\qquad
\mathbf B_y(P)=\begin{pmatrix}1&0&-\frac1{zq(1-y)}\\[2pt]0&\frac1{1-y}&\frac1{zq(1-y)}\\[2pt]0&-\frac y{1-y}&0\end{pmatrix},\qquad\Pi=\begin{pmatrix}1&0&0\\0&0&1\\0&1&0\end{pmatrix}.
\]
For $y=-q$ the matrix $\mathbf A_y$ is the matrix $\mathbf A(z)$ of Remark \ref{rem:shift}.

\begin{lemma}\label{lem:fshift}
For $x\in\HH$:
\begin{align*}
\bJ(\sigma_1P)&=\Pi\,\bJ(P)=\bJ(\tau_1P),\\
\bJ(\sigma_xP)&=\operatorname{diag}(1,\mu^{-1},-\mu^{-1})\;\bJ(P)\;\mathbf A_y(P),\\
\bJ(\tau_xP)&=\operatorname{diag}\Bigl(1,\,-\frac{1-y}{y\mu},\,\frac{1-y}{y\mu}\Bigr)\;\bJ(P)\;\mathbf B_y(P),
\end{align*}
and $\mathbf A_y(P)\,\mathbf B_y(\sigma_xP)=\mathbf B_y(P)\,\mathbf A_y(\tau_xP)$. Hence there are unique matrices $\mathbf M_{n,s}(P)$, $(n,s)\in\Z^2$, with $\mathbf M_{1,0}=\mathbf A_y$, $\mathbf M_{0,1}=\mathbf B_y$ and
\[
\mathbf M_{n+n',s+s'}(P)=\mathbf M_{n,s}(P)\;\mathbf M_{n',s'}(\sigma_x^n\tau_x^sP).
\]
Their entries are rational functions of $(z,y,q)$ with real coefficients, they have the first column $(1,0,0)^{\!\top}$, and $\mathbf M_{n,0}(a,0,x)$ is the matrix $\mathbf M_n(z;q)$ of Section \ref{sec:group}.
\end{lemma}

\begin{proof}
The shifts $\sigma_1$ and $\tau_1$ replace $(\zeta_1,\mu)$ by $(-\zeta_1,-\mu)$, which exchanges the rows $2$ and $3$. We have $\mu=-q^{1/4}/(y\zeta_1)$ and $\zeta_1^2=-zq/y$.

\emph{$\sigma_x$.} Row 1 is \eqref{eq:Ly}, solved for $\fF(zq^2,y;q)$. The shift replaces $(\zeta_1,\mu)$ by $(\zeta_1q^{1/2},\mu q^{-1/2})$. With $-1/(zqy)=\mu^2q^{-1/2}$ and $1/y=-\mu\zeta_1q^{-1/4}$ the third entry of the second row of $\bJ(P)\mathbf A_y$ is $\mu^2q^{-1/2}[H(\zeta_1)-\zeta_1q^{1/4}H(\zeta_1q^{1/2})]=\mu^2q^{-1/2}H(\zeta_1q)$, by \eqref{eq:W}; so this row is $\mu$ times the second row of $\bJ(\sigma_xP)$. The third row has $-\zeta_1$, $-\mu$.

\emph{$\tau_x$.} Row 1: from $(yq;q)_n=(y;q)_n(1-yq^n)/(1-y)$, $(1-y)\,\fF(z,yq)=\fF(z,y)-y\,\fF(zq,y)$, and with \eqref{eq:Ly}, $(1-y)\,\fF(zq,yq)=(\fF(z,y)-1)/(zq)$. The shift replaces $(\zeta_1,\mu)$ by $(\zeta_1q^{-1/2},\mu q^{-1/2})$. By \eqref{eq:W}, $H(\zeta_1q^{-1/2})=H(\zeta_1q^{1/2})+\zeta_1q^{-1/4}H(\zeta_1)$, and $-y\mu\zeta_1q^{-1/4}=1$, $-y\mu^2q^{-1/2}=1/(zq)$; so the second row of $\bJ(P)\mathbf B_y$ is $-y\mu/(1-y)$ times $(0,\ H(\zeta_1q^{-1/2}),\ \mu q^{-1/2}H(\zeta_1))$.

The two diagonal factors commute in the required sense: at $\tau_xP$ and at $\sigma_xP$ the number $\mu$ is $\mu q^{-1/2}$, so both orders give $\operatorname{diag}(1,\epsilon,\epsilon)$ with $\epsilon=-(1-y)q^{1/2}/(y\mu^2)$. Since $\bJ$ is invertible, the relation between $\mathbf A_y$ and $\mathbf B_y$ follows for $x\in\HH$, and it is an identity of rational functions.
\end{proof}

\begin{lemma}\label{lem:Wshift}
As meromorphic functions of $(a,\kappa,x)$, $x\in\C\setminus(-\infty,0]$:
\begin{align*}
W(\sigma_xP)&=W(P)\,\mathbf A_y(P),& W(\tau_xP)&=W(P)\,\mathbf B_y(P),\\
W(\sigma_1P)&=\mathbf A_y(\sigma_x^{-1}\sS P)\,W(P),& W(\tau_1P)&=\mathbf B_y(\tau_x^{-1}\sS P)\,W(P).
\end{align*}
Hence $W(\lambda_{m,n;r,s}P)=\mathbf M_{-m,-r}(\sS P)^{-1}\,W(P)\,\mathbf M_{n,s}(P)$.
\end{lemma}

\begin{proof}
\emph{$\sigma_x$.} $R$ does not change, and every row of $\bS_y$, as a function of $a$, satisfies \eqref{eq:Ly} with the right side $1$ (row 1) or $0$ (rows 2, 3): for the rows 2 and 3 this is the three-term relation of $I$ in the direction $b$ \cite[Proposition 3.3]{I} with $\nu(\sigma_xP)=q^{-1/2}e^{-2\pi ic_0}\nu(P)$, and for the first row it follows from Proposition \ref{prop:M} (ii), whose coefficients do not change under $\sigma_x$. This is the first relation.

For the other three let $x\in\HH$; they continue to the cut plane. By Theorem \ref{thm:frame} (i), $W(P)=\bJ(\sS P)^{-1}\Lambda_\sS(P)\,\bJ(P)$. With $\sS\sigma_1=\sigma_x^{-1}\sS$, $\sS\tau_x=\tau_1\sS$, $\sS\tau_1=\tau_x^{-1}\sS$ and Lemma \ref{lem:fshift} the three relations are equivalent to identities between the elementary matrices, and with $\Lambda_\sS=\bigl(\begin{smallmatrix}1&0&0\\0&\rho&\rho\\0&-\rho&\rho\end{smallmatrix}\bigr)$ these reduce to
\[
\rho(\sigma_1P)=\mu(\sigma_x^{-1}\sS P)\,\rho(P),\qquad\rho(\tau_xP)=\frac{y\mu}{1-y}\,\rho(P),\qquad\rho(\tau_1P)=-\Bigl[\frac{y\mu}{1-y}\Bigr]_{\tau_x^{-1}\sS P}\rho(P).
\]
These follow from the definitions. With $\mu(P)=e^{-\pi i(a+c_0+3x/2)}$: under $\sigma_1$, $\nu$ is multiplied by $-e^{-2\pi ic_0/x}$, $e^{-\pi ia_1^2/(2x)}$ by $e^{-\pi i(2a_1+1)/(2x)}$ and $1/k$ by $e^{\pi i/x}$, which gives $\rho(\sigma_1P)/\rho(P)=e^{-\pi i(1+(a+c_0-1/2)/x)}$, and this is $\mu$ at $\sigma_x^{-1}\sS P$. Under $\tau_x$, $\Phi_b(i\kappa/b)$ is divided by $1-y$ (functional equation), and the exponential factors and the sign of $k$ give $\rho(\tau_xP)/\rho(P)=-e^{\pi i(c_0-a+x/2)}/(1-y)$, where $y\mu=-e^{\pi i(c_0-a+x/2)}$. Under $\tau_1$, $\Phi_b(i\kappa/b)$ is divided by $1-\tilde w/p$, and $\rho(\tau_1P)/\rho(P)=e^{\pi i(c_0-a+3/2)/x}/(1-\tilde w/p)$; at $\tau_x^{-1}\sS P$ the second variable is $\tilde w/p$ and $y\mu=-e^{\pi i(c_0-a+3/2)/x}$. The last formula combines the four relations with the rule for $\mathbf M_{n+n',s+s'}$, using that $\mathbf M_{n,s}$ does not change under $\sigma_1$, $\tau_1$.
\end{proof}

\begin{lemma}\label{lem:Uy}
Let $|q|>1$ and $y\in\C$, $y\ne0$, $y\ne q^{-m}$ for $m\ge0$.
\begin{itemize}
\item[(i)] If $f(z)=\sum_{n\in\Z}c_nz^n$ converges on an annulus and $f(z)-zq\,f(zq)+zqy\,f(zq^2)=\kappa_0$ with a constant $\kappa_0$, then $\kappa_0=0$ and $f=0$.
\item[(ii)] If $\mathbf V(z)=\bigl(\begin{smallmatrix}1&v\\0&V\end{smallmatrix}\bigr)$ is holomorphic on $\C\setminus\{0\}$ and $\mathbf A_y(z)\,\mathbf V(zq)=\mathbf V(z)\,\mathbf A_y(z)$, then $\mathbf V=1$.
\end{itemize}
\end{lemma}

\begin{proof}
These are Lemmas \ref{lem:U0} and \ref{lem:U} with $y$ in place of $-q$, and the proofs are the same with the following recursions. (i) $c_n=q^n(1-yq^{n-1})\,c_{n-1}+\kappa_0\delta_{n,0}$. For $n\ge1$ the factor does not vanish, since $y\ne q^{1-n}$, and a coefficient $c_n\ne0$ with $n\ge0$ forces growth like $|y|^n|q|^{n^2}$. If $c_n=0$ for all $n\ge0$ and $y\notin\{q,q^2,\dots\}$: $c_{-1}=-\kappa_0/(1-y/q)$ and $c_{-m-1}=q^m\,c_{-m}/(1-yq^{-m-1})$, which grow like $|q|^{m^2/2}$ unless $\kappa_0=0$. If $y=q^k$ with $k\ge1$, the equation at $n=1-k$ gives $c_{1-k}=0$, then $c_n=0$ for $1-k\le n\le-1$ and $\kappa_0=0$ from $n=0$, and the recursion below $-k$ has no vanishing factor. (ii) With $V=\bigl(\begin{smallmatrix}g&u\\r&s\end{smallmatrix}\bigr)$: $r(z)=-zy\,u(z/q)$, $s(z)=g(zq)-zq\,u(z)$, $g_n(1+q^n)=q\,u_{n-1}$ for $n\ne0$, $u_0=0$ and
\[
u_n=\frac{q^{n+2}(1-q^n)}{y\,(1+q^n)(1-q^{2n+1})}\;u_{n-1}\qquad(n\ne0),
\]
so $u=0$ and $V=g_0$ as before; the row gives $v_1(z)-zq\,v_1(zq)+zqy\,v_1(zq^2)=1-g_0$, and (i) applies.
\end{proof}

\subsubsection*{Words and their matrices}
Let $\rho_0(a_0,\kappa,x)=(-\bar a_0,-\bar\kappa,-\bar x)$ and $\sS^{-1}=\rho_0\sS\rho_0:(a_0,\kappa,x)\mapsto(-a_0/x,-\kappa/x,-1/x)$, the inverse of the map $\sS$. A \emph{word} is a product $\hat w=\ell_k\cdots\ell_1$ of letters $\sS$, $\sS^{-1}$, $\sT$, $\sT^{-1}$. With $Q_0=P$ and $Q_j=\ell_j\cdot Q_{j-1}$ let
\begin{gather*}
\Omega_{\hat w}(P)=\Omega_{\ell_1}(Q_0)\,\Omega_{\ell_2}(Q_1)\cdots\Omega_{\ell_k}(Q_{k-1}),\\
\Omega_{\sT^{\pm1}}=1,\qquad\Omega_\sS(Q)=W(Q)^{-1},\qquad\Omega_{\sS^{-1}}(Q)=\overline{W(\rho_0Q)}^{\,-1}.
\end{gather*}
For the words of Theorem \ref{thm:words2} this is the matrix defined there. For $g$ with $C<0$ and $g^*=\bigl(\begin{smallmatrix}A&-B\\-C&D\end{smallmatrix}\bigr)$ the \emph{canonical word} of $g$ is $\hat g=\rho_0\,\widehat{g^*}\rho_0$, the word of $g^*$ with every letter inverted; then $\Omega_{\hat g}(P)=\overline{\Omega_{\widehat{g^*}}(\rho_0P)}$, it is meromorphic for $x\in D_g$, and Theorem \ref{thm:words2} (i) holds for it with $\Lambda_{\hat g}(P)=\Pi\,\overline{\Lambda_{\widehat{g^*}}(\rho_0P)}\,\Pi$, because $\overline{\bJ(\rho_0Q)}=\bJ(Q)$ for the reflection in the coordinates $(a,c_0,x)\mapsto(-\bar a,-\bar c_0,-\bar x)$, and $\rho_0$ differs from it by $\sigma_1$. For $C=0$, $D=1$ the canonical word is $\sT^B$.

By Lemma \ref{lem:Wshift}, by its complex conjugate at $\rho_0P$ (note $\rho_0\lambda_{m,n;r,s}=\lambda_{-m,n;-r,s}\rho_0$), and by the two rules for $\sS\lambda$ and $\sT\lambda$, every word $\hat w$ with the matrix $\bigl(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\bigr)$ satisfies
\begin{equation}\label{eq:covy}
\Omega_{\hat w}(\lambda_{m,n;r,s}P)=\mathbf M_{n,s}(P)^{-1}\;\Omega_{\hat w}(P)\;\mathbf M_{-Cm+Dn,\,-Cr+Ds}(\hat w\cdot P),
\end{equation}
wherever its factors are meromorphic: along the word the right factor of one letter is the inverse of the left factor of the next. This is Lemma \ref{lem:cov} for the family.

\begin{theorem}\label{thm:full}
\begin{itemize}
\item[(i)] \emph{The inverse of $W$.} For $x\in\C\setminus(-\infty,0]$: $\ W(P)^{-1}=\overline{W(\rho_0\,\sS P)}$. Equivalently, $\Omega_{\sS^{-1}}(Q)=W(\sS^{-1}Q)$ for $x\in\C\setminus[0,\infty)$, so $\Omega_\sS(P)\,\Omega_{\sS^{-1}}(\sS P)=1$.
\item[(ii)] \emph{Two words.} Let $\hat w_1$, $\hat w_2$ be words with the same matrix $g\in SL_2(\Z)$. Then $\hat w_1\cdot P=\tau_1^{r_0}\tau_x^{s_0}\,(\hat w_2\cdot P)$ with integers $r_0,s_0$ that do not depend on $P$, and
\[
\Omega_{\hat w_1}(P)=\Omega_{\hat w_2}(P)\;\mathbf M_{0,s_0}(\hat w_2\cdot P)
\]
for all $x\in\HH$, and on every connected open set of $x$ that contains a point of the lower half-plane and on which both sides are meromorphic.
\item[(iii)] \emph{The cocycle.} Let $g_1,g_2\in SL_2(\Z)$ be such that none of $g_1$, $g_2$, $g_1g_2$ is $-\sT^n$, with the canonical words $\hat g_1$, $\hat g_2$, $\hat g_{12}$. Then, with the integer $s_0$ of (ii) for the words $\hat g_1\hat g_2$ and $\hat g_{12}$,
\[
\Omega_{\hat g_2}(P)\;\Omega_{\hat g_1}(\hat g_2\cdot P)=\Omega_{\hat g_{12}}(P)\;\mathbf M_{0,s_0}(\hat g_{12}\cdot P)
\]
for all $x$ with $x\in D_{g_2}$, $g_2\cdot x\in D_{g_1}$ and $x\in D_{g_1g_2}$.
\end{itemize}
\end{theorem}

\begin{proof}
\emph{(i).} Let $\mathbf V(P)=\Omega_\sS(P)\,\Omega_{\sS^{-1}}(\sS P)=W(P)^{-1}\,\overline{W(\rho_0\sS P)}^{\,-1}$. It is meromorphic for $x\in\C\setminus(-\infty,0]$, because $\rho_0\sS P$ has the modulus $1/\bar x$; its poles do not depend on $a$ (Theorem \ref{thm:frame} (iii)), and it has the form $\bigl(\begin{smallmatrix}1&*\\0&*\end{smallmatrix}\bigr)$. The word $\sS^{-1}\sS$ has the matrix $1$ and maps $P$ to $P$, so by \eqref{eq:covy}, $\mathbf V(\lambda_{m,n;r,s}P)=\mathbf M_{n,s}(P)^{-1}\mathbf V(P)\,\mathbf M_{n,s}(P)$. Fix $x$ with $\im x<0$ and $\kappa$ outside a countable set. Then $\mathbf V$ is entire in $a$ with the period $1$, hence a holomorphic function of $z\ne0$, and $\mathbf A_y(z)\mathbf V(zq)=\mathbf V(z)\mathbf A_y(z)$ with $|q|>1$. By Lemma \ref{lem:Uy}, $\mathbf V=1$, and this continues to the cut plane, which is connected. For the second form put $Q=\sS P$.

\emph{The relation $\sS^4=1$, for $x\in\HH$.} From the definitions,
\[
\rho(P)=\frac{e^{-3\pi i/4}}{\sqrt2\;b}\;\Phi_b(i\kappa/b)\;e^{\pi iE(P)},\qquad E(P)=-a+\frac{c_0^2-2ac_0}x-\frac x3-\frac7{12x}-\frac{a_1^2}{2x}+\frac{a+c_0}x .
\]
Along $P,\sS P,\sS^2P,\sS^3P$ the numbers $b$ are $b_0,b_1,b_0,b_1$ with $b_0b_1=i$; the arguments of $\Phi$ are $s_0,s_1,-s_0,-s_1$ with $s_0^2=-\kappa^2/x=-s_1^2$, so by the inversion relation the four values of $\Phi$ multiply to $1$; and the four values of $E$ add up to $-3$. So the four numbers $\rho$ multiply to $\frac14e^{-3\pi i}\cdot(-1)\cdot e^{-3\pi i}=-\frac14$, and since $\bigl(\begin{smallmatrix}1&1\\-1&1\end{smallmatrix}\bigr)^4=-4$, the product of the four matrices $\Lambda_\sS$ is $1$. By Theorem \ref{thm:frame} (i) and $\sS^4P=P$, $\bJ(P)=\bJ(P)\,\Omega_\sS(P)\Omega_\sS(\sS P)\Omega_\sS(\sS^2P)\Omega_\sS(\sS^3P)$, so $\Omega_{\sS^4}=1$ on $\HH$.

\emph{The relation $(\sT\sS\sT)(\sS\sT)=\tau_1\tau_x^{-1}\sS$.} Let $\mathbf Y(P)=\Omega_\sS(P)\,\mathbf M_{0,-1}(\sS P)\,\Omega_{(\sT\sS\sT)(\sS\sT)}(P)^{-1}$. The two words have the matrix $\sigma$, and their end points differ by $\tau_1\tau_x^{-1}$; by \eqref{eq:covy} and the rule for $\mathbf M$, both $\Omega_\sS(P)\mathbf M_{0,-1}(\sS P)$ and $\Omega_{(\sT\sS\sT)(\sS\sT)}(P)$ get the factors $\mathbf M_{n,s}(P)^{-1}$ on the left and $\mathbf M_{-m,-r}(\tau_x^{-1}\sS P)$ on the right. So $\mathbf Y$ has the covariance of $\mathbf V$. It is meromorphic for $x\in\C\setminus(-\infty,0]$, since the moduli $x+1$ and $x/(x+1)$ of the two factors $W$ are in the cut plane. As in (i), $\mathbf Y=1$.

\emph{(ii).} The group $SL_2(\Z)$ is presented by the matrices $\sigma$, $\sT$ as generators and the relations $\sigma^4=1$, $(\sT\sigma\sT)(\sigma\sT)=\sigma$. So two words with the same matrix are connected by a chain of moves, each of which replaces a subword $\hat e$ by $\hat e'$ for one of the pairs $\{\sS\sS^{-1},1\}$, $\{\sS^{-1}\sS,1\}$, $\{\sT\sT^{-1},1\}$, $\{\sT^{-1}\sT,1\}$, $\{\sS^4,1\}$, $\{(\sT\sS\sT)(\sS\sT),\sS\}$. For each pair we have shown $\hat e\cdot Q=\tau_1^{r_e}\tau_x^{s_e}(\hat e'\cdot Q)$ and $\Omega_{\hat e}(Q)=\Omega_{\hat e'}(Q)\,\mathbf M_{0,s_e}(\hat e'\cdot Q)$ for all $Q$ with modulus in $\HH$ (for the first two pairs this is (i), which also gives $\Omega_{\sS^{-1}}(Q)\Omega_\sS(\sS^{-1}Q)=1$). In a word $\hat u\hat e\hat v$ the part $\hat u$ is then applied at a point shifted by $\tau_1^{r_e}\tau_x^{s_e}$, and by \eqref{eq:covy} its matrix gets the inverse of $\mathbf M_{0,s_e}$ on the left and a matrix $\mathbf M_{0,s'}$ at the end point on the right. So every move changes $\Omega$ by a factor $\mathbf M_{0,s'}$ at the end point, and the factors of a chain multiply by the rule for $\mathbf M$. The integers $r_0$, $s_0$ are unique because $1$ and $g\cdot x$ are linearly independent over $\Q$ for generic $x$. For a connected open set $U$ that meets the lower half-plane, the quotient $\Omega_{\hat w_2}(P)\,\mathbf M_{0,s_0}(\hat w_2P)\,\Omega_{\hat w_1}(P)^{-1}$ has the covariance of $\mathbf V$ by \eqref{eq:covy}, and Lemma \ref{lem:Uy} applies as in (i).

\emph{(iii).} The left side is $\Omega$ of the word $\hat g_1\hat g_2$. The three matrices are meromorphic on the set $U$ of the $x$ named (Theorem \ref{thm:words2} (ii) and its reflection). Every connected component of $U$ contains $\HH$ or the lower half-plane, and (ii) applies to each.
\end{proof}

\begin{corollary}\label{cor:rel}
Let $g\in\Gamma_0(2)$ with $C>0$, let $\Omega_g(a,x)$ be the matrix of Theorem \ref{thm:group} and $\hat g$ the canonical word of Lemma \ref{lem:word2}, and let $P=(a,0,x)$ and $P_g=(a/(Cx+D),\,0,\,g\cdot x)$ in the coordinates $(a,c_0,x)$. Then $\hat g\cdot P=\sigma_1^{(1-A)/2}\sigma_x^{C/2}\tau_1^{r_g}\tau_x^{s_g}P_g$ with integers $r_g$, $s_g$, and
\[
\Omega_{\hat g}(a,0,x)=\Omega_g(a,x)\;\mathbf M_{C/2,\,s_g}(P_g)\qquad\text{on }\C\times D_g .
\]
So on $\Gamma_0(2)$ and at $y=-q$ the two constructions, by the matrices $\bS$, $\bS^c$ of the type $y=-q$ and by the matrices $W$ of the family, differ by a rational matrix; the same holds for $C<0$, with $\Omega_g$ of Theorem \ref{thm:group} (iii). With Theorem \ref{thm:full} (ii) it follows that the cocycle law of Theorem \ref{thm:cocycle} (ii) holds for all signs: for all $g_1,g_2\in\Gamma_0(2)$ such that none of $g_1$, $g_2$, $g_1g_2$ is $\pm\sT^n$,
\[
\Omega_{g_1g_2}(a,x)=\Omega_{g_2}(a,x)\;\Omega_{g_1}\bigl(g_2\cdot(a,x)\bigr)
\]
for all $a$ and all $x$ at which the three matrices are defined, that is, for $x\in D_{g_2}\cap D_{g_1g_2}$ with $g_2\cdot x\in D_{g_1}$.
\end{corollary}

\begin{proof}
The first coordinate of $\hat g\cdot P$ in the coordinates $(a_0,\kappa,x)$ is $(a-\frac12)/(Cx+D)$, and $1/(Cx+D)=A-C\,(g\cdot x)$; the second is $\frac x2/(Cx+D)$ up to the lattice, and $x/(Cx+D)=-B+D\,(g\cdot x)$, where $D$ is odd and $C$ is even. This gives the shifts. Let $\mathbf Z(a,x)=\Omega_g(a,x)\,\mathbf M_{C/2,s_g}(P_g)\,\Omega_{\hat g}(a,0,x)^{-1}$. By Lemma \ref{lem:cov}, by \eqref{eq:covy} and by the rule for $\mathbf M$ it satisfies $\mathbf Z(a+1,x)=\mathbf Z(a,x)$ and $\mathbf Z(a+x,x)=\mathbf A(z)^{-1}\mathbf Z(a,x)\mathbf A(z)$. For $\im x<0$ it is entire in $a$: at $\kappa=\frac x2$ the poles of $\Omega_{\hat g}^{\pm1}$ lie at real $x$ (Theorem \ref{thm:words2} (ii)), and the matrices $\mathbf M$ at $y=-q$ have poles only where $1+q^k=0$. By Lemma \ref{lem:U}, $\mathbf Z=1$ for $\im x<0$, and $D_g$ is connected. For $g$ with $C<0$ take complex conjugates at the reflected point (Theorem \ref{thm:group} (iii)). For the cocycle law let $x$ be non-real, let $P_{12}=P_{g_1g_2}$, and let $\hat u=\hat g_1\hat g_2$ be the word that applies $\hat g_2$ first; its matrix is $g_1g_2$, and $\Omega_{\hat u}(P)=\Omega_{\hat g_2}(P)\,\Omega_{\hat g_1}(\hat g_2\cdot P)$ by the definition of the matrix of a word. The point $\hat g_2\cdot P$ is a lattice shift of $P_{g_2}$, and by \eqref{eq:covy} the matrix $\Omega_{\hat g_1}$ at this point is $\Omega_{\hat g_1}(P_{g_2})$ with the inverse of the factor $\mathbf M$ of $g_2$ on the left and a matrix $\mathbf M$ on the right. With the formula of the corollary for $g_2$ at $P$ and for $g_1$ at $P_{g_2}$, and with the rule for the product of the matrices $\mathbf M$ (which do not change under $\sigma_1$, $\tau_1$), this gives $\Omega_{\hat u}(P)=\Omega_{g_2}(a,x)\,\Omega_{g_1}(g_2\cdot(a,x))\,\mathbf M_{n,s}(P_{12})$, where $\hat u\cdot P=\sigma_1^{m}\sigma_x^{n}\tau_1^{r}\tau_x^{s}P_{12}$. On the other hand, by Theorem \ref{thm:full} (ii) for the words $\hat u$ and $\hat g_{12}$ and by the formula of the corollary for $g_1g_2$, $\Omega_{\hat u}(P)=\Omega_{g_1g_2}(a,x)\,\mathbf M_{n',s'}(P_{12})$ with $\hat u\cdot P=\sigma_1^{m'}\sigma_x^{n'}\tau_1^{r'}\tau_x^{s'}P_{12}$. For non-real $x$ the four exponents of a lattice shift are determined by the two points, so $(n,s)=(n',s')$; the matrices $\mathbf M_{n,s}$ are invertible, and the law follows for non-real $x$. The real points of the domain are limits of non-real ones, and the three matrices are continuous there, since $\Omega_g$ is holomorphic on $\C\times D_g$.
\end{proof}

\section{The fixed point: $\varphi_0$ and $\varphi_1$}\label{sec:fixed}

The point $\kappa=0$, where $y=-q^{1/2}$, is fixed by $\sS$. It lies outside $\Xi(x)$ for every $x$: a line can pass between the kernel poles $s_{-1}=-ib$ and $s_0=0$. Let $r=q^{1/2}=e^{\pi ix}$, $\tilde r=p=e^{-\pi i/x}$, and
\[
U(z;r)=\fF(z,-r;r^2)=\sum_{n\ge0}z^n\,r^{n(n+1)}\,(-r;r^2)_n,\qquad\mathbf U(a_0;x)=\bJ\bigl(a_0+\tfrac12,\,-\tfrac x2,\,x\bigr),
\]
the frame with the first row $(1,U(z;r),U(zr^2;r))$. With the fifth-order mock theta functions $\varphi_0(r)=\sum_{n\ge0}r^{n^2}(-r;r^2)_n$ and $\varphi_1(r)=\sum_{n\ge0}r^{(n+1)^2}(-r;r^2)_n$,
\[
U(1/r;r)=\varphi_0(r),\qquad r\,U(r;r)=\varphi_1(r),\qquad U(z;r)=\cW(-z;-r).
\]

\begin{proposition}\label{prop:fixed}
For $x\in\HH$ and all $a_0$, with $W$ and $\Lambda_\sS$ at the point $(a_0+\frac12,-\frac x2,x)$:
\[
\mathbf U(a_0/x;\,-1/x)=\Lambda_\sS\;\mathbf U(a_0;x)\;W^{-1},\qquad\mathbf U(a_0;x+2)=\mathbf U(a_0;x),
\]
and $W$, $W^{-1}$ are holomorphic in $(a_0,x)$ for $x\in\C\setminus(-\infty,0]$. So the frame of $U$ is mapped to itself by the group generated by $x\mapsto-1/x$ and $x\mapsto x+2$, with matrices of state integrals.
\end{proposition}

\begin{proof}
Theorem \ref{thm:frame} (i) at $\kappa=0$; $\Phi_b(0)$ has neither a zero nor a pole. For the second statement, $\sT^2$ maps the point to $(a_0+\frac12,-\frac x2,x+2)$, which is the point of $\mathbf U(a_0;x+2)$ with $c_0$ raised by $1$; by Theorem \ref{thm:frame} (ii), $\bJ(\sT^2\cdot P)=\Theta^2\,\bJ(P)$, and $\Theta^2$ exchanges the rows $2$ and $3$, as does the change of $c_0$ by $1$ (which replaces $(\zeta_1,\mu)$ by $(-\zeta_1,-\mu)$).
\end{proof}

Let $s_1,s_2$ be as in \cite[Section 2.6]{I}, $\cS=\frac2{\sqrt5}\bigl(\begin{smallmatrix}s_2&s_1\\s_1&-s_2\end{smallmatrix}\bigr)$, so that $\cS^2=1$, and for $\tau\in\HH$ let
\[
\widetilde\Phi(\tau)=\begin{pmatrix}r^{-1/120}\,\varphi_0(r)\\r^{-49/120}\,\varphi_1(r)\end{pmatrix},\qquad r=e^{\pi i\tau},
\]
with $r^\alpha=e^{\pi i\tau\alpha}$. In the next theorem the modulus is called $\tau$, so $b=\tau^{1/2}$, $q=e^{2\pi i\tau}=r^2$ and $p=e^{-\pi i/\tau}$.

\begin{theorem}\label{thm:phi}
For $\tau\in\HH$,
\begin{equation}\label{eq:philaw}
\widetilde\Phi(\tau)=(-i\tau)^{-1/2}\;\cS\;\widetilde\Phi(-1/\tau)+N(\tau),
\end{equation}
where:
\begin{itemize}
\item[(i)] $N$ is the pair of kernel integrals over a line that passes between $-ib$ and $0$,
\[
N(\tau)=\frac ib\;p^{-1/24}\begin{pmatrix}q^{1/60}\,J_0(1/b)\\q^{19/60}\,J_0(b+1/b)\end{pmatrix},\qquad J_0(v)=\int_L\frac{e^{-\pi is^2+2\pi vs}}{\Phi_b(s)\,(1-e^{2\pi s/b})}\,ds ;
\]
\item[(ii)] with $t=2\pi i/(\tau-1)$, the Mordell integrals $\mathbf L(\alpha)=\bigl(L(\frac25,\alpha),\,L(\frac15,\alpha)\bigr)^{\!\top}$ of \cite[Section 2.6]{I}, $D=\operatorname{diag}(e^{-11\pi i/30},e^{\pi i/30})$ and $D_1=\operatorname{diag}(e^{\pi i/120},e^{49\pi i/120})$,
\[
N(\tau)=\frac{\sqrt{15}\;t}\pi\;\cS\,D_1\,\cS\,\Bigl[e^{\pi i/4}\,D\,\mathbf L(10t)-i\,(-i\tau)^{1/2}\,\mathbf L(10\tau t)\Bigr].
\]
\end{itemize}
Part (i) is proved given \cite[Theorem 2.6 (i)]{I}, and part (ii) given \cite[Theorem 2.6 (ii), (iii)]{I}.
\end{theorem}

\begin{proof}
(i) We use Theorem \ref{thm:Y} with $k=0$ at the point $(a,c_0,x)=(1-\frac\tau2,-\frac\tau2,\tau)$ and at $a+\tau$. There $\kappa=0$, $y=-r$, $\tilde w=-1$, $z=1/r$ respectively $r$, $a_1=1$ respectively $1+\tau$, and $T=-1/p$. So $\tilde wpT=1$, the dual series are $\fF(1/p,-p;p^2)=\varphi_0(p)$ and $\fF(p,-p;p^2)=\varphi_1(p)/p$, and
\begin{align*}
\varphi_0(r)&=\nu\,\bigl[J_0(1/b)+I(0)\,\varphi_0(p)+I(1/b)\,\varphi_1(p)/p\bigr],\\
\varphi_1(r)/r&=\nu\,\bigl[J_0(b+1/b)+I(b)\,\varphi_0(p)+I(b+1/b)\,\varphi_1(p)/p\bigr].
\end{align*}
In \eqref{eq:nu}, $e^{-\pi ia}=-q^{1/4}$, $e^{\pi ic_0^2/\tau}=q^{1/8}$ and $e^{-2\pi iac_0/\tau}=-q^{-1/4}$, and $\nu$ is the same at $a$ and $a+\tau$; so $\nu=i\,\Phi_b(0)/b$. Further $\Phi_b(0)=q^{1/48}p^{-1/24}$: the squares agree by \cite[Lemma 3.1 (i)]{I}, both sides are holomorphic without zeros on $\HH$, and both are $1$ at $\tau=i$. The four state integrals are given by \cite[Theorem 2.6 (i)]{I}. Collecting the powers, with $i\,e^{-\pi i/4}/b=(-i\tau)^{-1/2}$, $\frac1{48}-\frac1{60}=\frac1{240}$, $\frac1{30}-\frac1{24}=-\frac1{120}$, $\frac{19}{30}-\frac1{24}-1=-\frac{49}{120}$ and $\frac12+\frac1{48}-\frac{19}{60}=\frac{49}{240}$, gives \eqref{eq:philaw} with the $N$ of (i).

(ii) The second and the fourth formula of \cite[Theorem 2.6 (ii)]{I} at a modulus $x\in\HH$ are, in vector form,
\[
\widehat\Psi(x)=-M(x)+2\,(\pi/t_x)^{1/2}\,\cS\,\widehat\Phi(x),\qquad t_x=-2\pi ix,
\]
where, at $q=e^{2\pi ix}$ and $p=e^{-\pi i/x}$,
\[
\widehat\Psi=\begin{pmatrix}2q^{11/60}\psi_1(q)\\2q^{-1/60}\psi_0(q)\end{pmatrix},\qquad\widehat\Phi(x)=\begin{pmatrix}p^{-1/120}\varphi_0(-p)\\p^{-49/120}\varphi_1(-p)\end{pmatrix},\qquad M=\begin{pmatrix}M_1\\M_0\end{pmatrix}.
\] Take $x=1/(1-\tau)$; then $x$ and $x-1=\tau/(1-\tau)$ are in $\HH$, and $t_x=t$, $t_{x-1}=\tau t$. At $x$ we have $-p=r$ and $p^\alpha=r^\alpha e^{-\pi i\alpha}$, so $\widehat\Phi(x)=D_1\widetilde\Phi(\tau)$; at $x-1$ we have $-p=\tilde r=e^{-\pi i/\tau}$ and $p^\alpha=\tilde r^\alpha e^{\pi i\alpha}$, so $\widehat\Phi(x-1)=D_1^{-1}\widetilde\Phi(-1/\tau)$. The functions $\psi_0,\psi_1$ depend on $q$ only, so $\widehat\Psi(x-1)=D\,\widehat\Psi(x)$. Eliminating $\widehat\Psi$, with $(t_{x-1}/t_x)^{1/2}=\tau^{1/2}$,
\[
\widetilde\Phi(-1/\tau)=\tau^{1/2}\,D_1\cS D\cS D_1\,\widetilde\Phi(\tau)+\tfrac12\,(\tau t/\pi)^{1/2}\,D_1\cS\,\bigl[M(x-1)-D\,M(x)\bigr].
\]
A computation in the field of the $240$-th roots of unity gives $D_1\cS D\cS D_1=e^{-\pi i/4}\cS$. So the linear part is $(-i\tau)^{1/2}\cS$, the inverse of the one in \eqref{eq:philaw}, and $N=-(-i\tau)^{-1/2}\,\frac12(\tau t/\pi)^{1/2}\,\cS D_1\cS\,[M(x-1)-DM(x)]$. By \cite[Theorem 2.6 (iii)]{I}, $M(x)=(60t/\pi)^{1/2}\mathbf L(10t)$ and $M(x-1)=(60\tau t/\pi)^{1/2}\mathbf L(10\tau t)$, and $(-i\tau)^{-1/2}\tau=i(-i\tau)^{1/2}$, $(-i\tau)^{-1/2}\tau^{1/2}=e^{\pi i/4}$.
\end{proof}

\begin{remark}\label{rem:phi}
(a) The same four numbers that make the laws of $\psi_0$, $\psi_1$ classical in Part I, the state integrals at volume zero, appear at the fixed point, and the mixing matrix is the $S$-matrix of the Rogers--Ramanujan pair itself. In the matrix form, \eqref{eq:philaw} is the first row of Proposition \ref{prop:fixed} at $z=1/r$; the lower block of $W$ there is elementary.

(b) Comparing (i) and (ii): the kernel integrals with the kernel $1/(1-e^{2\pi s/b})$ at $v=1/b$ and $v=b+1/b$ are combinations of Mordell integrals at the two moduli $t$ and $\tau t$. The step ``$\psi_0,\psi_1$ depend on $q$ only'' in the proof of (ii) is the law of the type $y=-q$ under the translation; so (ii) is the relation $\sigma \sT\sigma=\sT^{-1}\sigma \sT^{-1}$ of the modular group, read on the three types of Corollary \ref{cor:action} (iii).

(c) Applying \eqref{eq:philaw} at $\tau$ and at $-1/\tau$ gives $N(\tau)=-(-i\tau)^{-1/2}\,\cS\,N(-1/\tau)$. Together with $\widetilde\Phi(\tau+2)=\operatorname{diag}(e^{-\pi i/60},e^{-49\pi i/60})\,\widetilde\Phi(\tau)$ this says that $\widetilde\Phi$ is a vector-valued mock modular object of weight $\frac12$ on the theta group, with $N$ as its period function for the inversion.

(d) Watson \cite[p.~274]{Wa} wrote that he had not found an exact transformation theory for the functions of the fifth order. Laws with Mordell integrals are in the survey of Gordon and McIntosh \cite{GM}, which we know through \cite{CDS}: there \cite[(8), (69)]{CDS} the pair $\frac32(\varphi_0(-Q)-\psi_0(Q^{1/2}))$, $-\frac32(\varphi_1(-Q)+Q^{1/2}\psi_1(Q^{1/2}))$ satisfies the law of $\chi_0$, $\chi_1$, with the integrals $L(\frac15,\cdot)$, $L(\frac25,\cdot)$. Theorem \ref{thm:phi} is a law for the pair $\varphi_0(r)$, $\varphi_1(r)$ itself under $\tau\mapsto-1/\tau$, with the same integrals at two moduli. We have not derived one form from the other.

(e) Part (ii) rests on \cite[Theorem 2.6 (iii)]{I}, the identification of the kernel integrals $M_0$, $M_1$ with Mordell integrals. In \cite{I} this was proved from relations of Watson between the fifth-order functions and the transformation law of $\chi_0$, $\chi_1$ quoted from the literature (and, in Lean, by comparison with the laws of $f_0$, $f_1$, proved there by the method of Zwegers). So at this one place Part I used the classical transformation theory, which it otherwise recovers. After Part I had appeared, a proof from the integrals themselves was written in the project repository (addendum v283 of 27 December 2026, Theorem 326 there); it uses Watson's relations, but no transformation law of a mock theta function. In outline: near $t=0$ the kernel integrals and the Mordell integrals are analytic in $t=-2\pi ix$ on a sector of opening $210^\circ$ and have there, uniformly, asymptotic expansions in powers of $t$ with remainders of Gevrey order $1$ (for the kernel integrals by moving the contour across the poles of the kernel, for the Mordell integrals by rotating the line of integration). The two expansions have the same coefficients: by \cite[Theorem 2.6 (i), (ii)]{I} and Watson's relations, $M_0$ and $M_1$ are, for $t\to0^+$ and up to exponentially small terms, $2e^{t/60}\varphi_0(-e^{-2t})$ and $-2e^{49t/60}\varphi_1(-e^{-2t})$, and the expansions of these two functions are computed from the double sums of Andrews \cite{A} with the Euler--Maclaurin formula in two variables. The difference is then exponentially small on a sector of opening larger than $\pi$, and so it vanishes. With this proof the laws of $f_0$, $f_1$, $\psi_0$, $\psi_1$ and of $\chi_0$, $\chi_1$ under $x\mapsto-1/x$, and Theorem \ref{thm:phi} (ii), are consequences of the formula of Part I, of identities of Rogers--Ramanujan type, of Watson's relations and of the transformation of the Rogers--Ramanujan pair; the transformation theory of the mock theta functions is no longer an input. The proof is not part of this paper, and no statement here depends on it. It was checked by a second model and is formalised in Lean by the same route (declarations \texttt{N77.n77\_w1\_t326\_direct} for the identity and \texttt{N77.n77\_w1\_c152\_one\_direct} for the laws); the formal proof of the identity does not depend on the transformation laws that are proved elsewhere in the formalisation.
\end{remark}

\section{Formalisation, computations, concordance}\label{sec:comp}

\subsection*{Formalisation}
The results of this paper are formalised in Lean~4 (version 4.36.0, with Mathlib) in the project repository \url{https://github.com/Quasimondo/mock-theta-census}, folder \texttt{lean/}, in the form in which they were first stated in the addenda of the repository (see the concordance below). The declarations, in the namespace \texttt{MockTheta}, are:
\begin{itemize}
\item Sections \ref{sec:matrix} to \ref{sec:Tgamma}: \texttt{N27.n27\_theorem20} (Theorem \ref{thm:matrix}, Corollary \ref{cor:converse}), \texttt{N73.n73g\_lemmaE} and \texttt{N33.n33\_propE} (Lemma \ref{lem:line}, Proposition \ref{prop:cont}), \texttt{N69.n69\_b\_theorem21} (Theorem \ref{thm:Tgamma}).
\item Section \ref{sec:across}: \texttt{N54.n54\_f\_prop1} (Proposition \ref{prop:refl}), \texttt{N54.n54\_f\_theorem23} (Theorem \ref{thm:across}), \texttt{N54.n54\_f\_prop2} and \texttt{N54.n54\_f\_theorem22} (Corollary \ref{cor:across}, Proposition \ref{prop:R}), \texttt{N54.n54\_f\_lemmaU0} and \texttt{N54.n54\_f\_lemmaU} (Lemmas \ref{lem:U0}, \ref{lem:U}), \texttt{N58.n58\_propU} (Proposition \ref{prop:U}), \texttt{N69.n69\_b\_propQ\_whole} (Lemma \ref{lem:dualshift} for $\bS$ and Remark \ref{rem:lower} (b)).
\item Section \ref{sec:group}: \texttt{N54.n54\_f\_lemmaSigma} (Lemma \ref{lem:level}), \texttt{lemmaW\_v33\_all} (Lemma \ref{lem:word}), \texttt{N58.n58\_theorem24} (Theorem \ref{thm:group}), \texttt{N58.n58\_lemmaC} and \texttt{N58.n58\_c\_lemmaC\_uv} (Lemma \ref{lem:cov}: for the words of Lemma \ref{lem:word} and the shifts by $1$ and by $x$, and for every word and every shift), \texttt{N58.n58\_theorem30} (Theorem \ref{thm:cocycle}; part (i) is its last clause, with the equality of the two matrices $\Lambda$ on $U\cap\HH$).
\item Section \ref{sec:boundary}: \texttt{N58.n58\_lemmaB} (Lemma \ref{lem:mono}), \texttt{N58.n58\_theorem25} (Theorem \ref{thm:boundary}), \texttt{N62.n62\_t\_propT} (Proposition \ref{prop:pert}).
\item Section \ref{sec:second}: \texttt{N34.n34\_l\_lemmaL} (Lemma \ref{lem:lines}), \texttt{N34.n34\_lemmaE} (Lemma \ref{lem:shifted}), \texttt{N37.n37\_thmY} and \texttt{N54.n54\_y\_thmYp} (Theorem \ref{thm:Y}), \texttt{N39.n39\_propM} (Proposition \ref{prop:M}).
\item Sections \ref{sec:full} and \ref{sec:fixed}: \texttt{N37.n37\_thm26} with \texttt{N39.n39\_propM} (Theorem \ref{thm:frame} (i), (ii)) and \texttt{N58.n58\_y\_thm29\_ii} for the word of one letter (Theorem \ref{thm:frame} (iii)), \texttt{lemmaW2\_all} (Lemma \ref{lem:word2}), \texttt{N58.n58\_y\_thm29} (Theorem \ref{thm:words2}), \texttt{N73.n73a\_thm28} (Theorem \ref{thm:phi}).
\item Section \ref{sec:full}, the last subsection: \texttt{N77.n77\_oo\_P373} (Lemmas \ref{lem:fshift}, \ref{lem:Wshift} and \eqref{eq:covy}), \texttt{N77.n77\_oo\_P372} (Lemma \ref{lem:Uy}), \texttt{N77.n77\_oo\_P374} and \texttt{N77.n77\_oo\_T306} (Theorem \ref{thm:full}), \texttt{N77.n77\_oo\_C142} (the formula of Corollary \ref{cor:rel}) and \texttt{N77.n77\_y2\_cor109\_cocycle} (the cocycle law for all signs in Corollary \ref{cor:rel}; this declaration was written for the statement of the paper).
\end{itemize}
Each formal statement was compared with the statement of the addendum by a second model (file \texttt{docs/lean-review.md} of the repository), and where the wording of this paper differs from the addendum's (Lemma \ref{lem:cov}, Theorem \ref{thm:cocycle} (i), Theorem \ref{thm:frame} (iii)) the declaration was compared with the statement of the paper. The results of Part I that are used here are formalised as described in \cite[Section 12]{I}.

\subsection*{Computations}
The ancillary files contain seven programs (Python~3 with mpmath, 30 digits) with their logs. They compute the objects from their definitions: $\Phi_b$ from the products for $\im x>0$, from the products at $1/b$ for $\im x<0$, and at $x=1$ from the dilogarithm (after a test against Faddeev's integral); the integrals by quadrature along lines; the series by summation.
\begin{itemize}
\item \texttt{anc/verify\_matrix.py} (Sections \ref{sec:setting} to \ref{sec:Tgamma}; two minutes): the determinants \eqref{eq:dets}, Theorem \ref{thm:matrix} with \eqref{eq:detS} and Corollary \ref{cor:converse}, the shift of Remark \ref{rem:shift}, Theorem \ref{thm:Tgamma}; to $2\cdot10^{-25}$.
\item \texttt{anc/verify\_across.py} (Section \ref{sec:across}; five minutes): Proposition \ref{prop:refl}; the three formulas for $\Omega_\gamma$ above and below the real axis; Lemma \ref{lem:dualshift}; Proposition \ref{prop:R}; Remark \ref{rem:lower}; to $4\cdot10^{-26}$.
\item \texttt{anc/verify\_group.py} (Sections \ref{sec:group}, \ref{sec:boundary}; six minutes): Lemma \ref{lem:word} for $220$ elements; Theorem \ref{thm:group} (i) for $\bigl(\begin{smallmatrix}3&2\\4&3\end{smallmatrix}\bigr)$; the two words of $\gamma$ of Remark \ref{rem:cocycle} (a); Lemma \ref{lem:cov} for both shifts; the traces of Lemma \ref{lem:mono}. To $2\cdot10^{-26}$, except one comparison in Lemma \ref{lem:cov}, where the quadrature loses digits ($2\cdot10^{-20}$ at $30$ digits, $5\cdot10^{-33}$ at $42$ digits).
\item \texttt{anc/verify\_zero.py} (the point $x=0$; under a minute): the matrix $\bS(a,1)$ with \eqref{eq:detS} and the two shifts, and the identities at order $0$ of Proposition \ref{prop:pert} with $\Omega_\gamma(a,0)$ from Corollary \ref{cor:across}; to $10^{-28}$.
\item \texttt{anc/verify\_second.py} (Section \ref{sec:second}; two minutes): Lemma \ref{lem:lines} (i) against a search for lines; Theorem \ref{thm:Y} for $k=0$ at four values of $y$, among them $y=-q^{1/2}$ and $y=q^{1/2}$, and for $k=1$, $k=-1$; Proposition \ref{prop:M} (ii) at a point where the line of the strip $2$ is needed; to $2\cdot10^{-30}$.
\item \texttt{anc/verify\_fixed.py} (Sections \ref{sec:full}, \ref{sec:fixed}; two minutes): Theorem \ref{thm:frame} (i), (ii) at a general point; Theorem \ref{thm:words2} (i) for $\gamma$ with a general $y$; Proposition \ref{prop:fixed}; Theorem \ref{thm:phi} (i) and (ii), with the Mordell integrals by quadrature, and the matrix identity in its proof; to $6\cdot10^{-29}$.
\item \texttt{anc/verify\_shifts.py} (Section \ref{sec:full}, the last subsection; four minutes): Lemmas \ref{lem:fshift} and \ref{lem:Wshift}; Theorem \ref{thm:full} (i); the two relations in its proof, $\sS^4=1$ with the product of the four matrices $\Lambda_\sS$, and the braid relation with its factor $\mathbf M_{0,-1}$; Corollary \ref{cor:rel} for $\gamma$, where $(r_g,s_g)=(2,-2)$; to $2\cdot10^{-22}$.
\end{itemize}
Two remarks on the numerics. For a word of several letters the point $x$ should be taken near $-D/C$; otherwise the image $g\cdot x$ is close to the real axis and the series converge slowly. And the direction of a line for $J_k$ must not be chosen by the width of its window of heights alone: for small $\delta$ the integrand decays slowly along the line, and the quadrature loses all digits. The statements were first proved and tested in the addenda of the repository; there a second model checked each addendum with programs of its own, and further models tested the chain in several rounds, whose reports are in the folder \texttt{docs/}.

\subsection*{Concordance}
The repository uses its own labels. Theorem \ref{thm:matrix}, Lemma \ref{lem:line}, Proposition \ref{prop:cont} and Theorem \ref{thm:Tgamma} are Theorem 20, Lemma E, Proposition E and Theorem 21 of its addendum v30. Proposition \ref{prop:refl}, Lemmas \ref{lem:U0}, \ref{lem:U} and Propositions \ref{prop:R}, \ref{prop:U} are Proposition 1, Lemmas U0, U, Theorem 22 (i) and Proposition U of v31; Theorem \ref{thm:across} is Theorem 23 of v32. Lemmas \ref{lem:level}, \ref{lem:word}, Theorem \ref{thm:group}, Lemma \ref{lem:mono}, Theorem \ref{thm:boundary} and Proposition \ref{prop:pert} are Lemmas $\Sigma$, W, Theorem 24, Lemma B, Theorem 25 and Proposition T of v33; Lemma \ref{lem:cov} and Theorem \ref{thm:cocycle} are Lemma C and Theorem 30 of v37, the lemma in a more general form. Theorem \ref{thm:Y} is Theorem Y of v34 and Theorem Y$'$ of v35; Lemmas \ref{lem:lines}, \ref{lem:shifted} and Proposition \ref{prop:M} are Lemmas L, E$'$ and Proposition M of v35. Theorem \ref{thm:frame} is Theorem 26 of v34, Lemma \ref{lem:word2} and Theorem \ref{thm:words2} are Lemma W2 and Theorem 29 of v37, and Theorem \ref{thm:phi} is Theorem 28 of v36. Lemmas \ref{lem:Uy}, \ref{lem:fshift}, \ref{lem:Wshift}, Theorem \ref{thm:full} and Corollary \ref{cor:rel} are Lemmas P372, P373, P374, Theorem 306 and Corollary 142 of v275; Theorem \ref{thm:full} (i) is also Theorem 27 of v35 in another form. The proof described in Remark \ref{rem:phi} (e) is Theorem 326 of v283, with Corollary 152 there. The repository writes $\Sigma(x)$ for the sector $\Xi(x)$, $S$, $T$ for the maps $\sS$, $\sT$, and $C_T$ for the matrix $\Theta$.

\section*{Use of AI tools}

The proofs and the text of this paper were produced with AI systems (Claude Fable 5.2 and Claude Opus 5.5, Anthropic), which also wrote the formalisation and the programs of Section \ref{sec:comp} and carried out the literature search. The results of the last subsection of Section \ref{sec:full} were first obtained by another system (Gemini Neon, Google) and then checked and formalised by the former two. The proof mentioned in Remark \ref{rem:phi} (e), which is not part of this paper, was also obtained by Gemini Neon and checked by Claude Opus 5.5. The author directed the project and is responsible for the content.


\begin{thebibliography}{GGMW}
\bibitem{A} G. E. Andrews, The fifth and seventh order mock theta functions, Trans. Amer. Math. Soc. 293 (1986), 113--134.
\bibitem{AGL} N. An, S. Garoufalidis, S. Y. Li, Algebraic aspects of holomorphic quantum modular forms, Res. Math. Sci. 11 (2024); arXiv:2403.02880.
\bibitem{BF} K. Bringmann, A. Folsom, Quantum Jacobi forms and finite evaluations of unimodal rank generating functions, Arch. Math. (Basel) 107 (2016), 367--378.
\bibitem{CDS} O. Costin, G. V. Dunne, A. Saraeb, On uniqueness of mock theta functions, arXiv:2604.20034 (2026).
\bibitem{GGMW} S. Garoufalidis, J. Gu, M. Mari\~no, C. Wheeler, Resurgence of Chern--Simons theory at the trivial flat connection, Comm. Math. Phys. 406 (2025), Paper No.~20; arXiv:2111.04763.
\bibitem{GM} B. Gordon, R. J. McIntosh, A survey of classical mock theta functions, in: Partitions, $q$-Series, and Modular Forms, Dev. Math. 23, Springer, New York, 2012, 95--144.
\bibitem{GRW} S. Garoufalidis, D. Radchenko, C. Wheeler, Real quadratic fields and finite quantum dilogarithms II: traces of quantum modular cocycles, arXiv:2611.12257 (2026).
\bibitem{GW} S. Garoufalidis, C. Wheeler, Modular $q$-holonomic modules, arXiv:2203.17029 (2022).
\bibitem{GZ} S. Garoufalidis, D. Zagier, Knots, perturbative series and quantum modularity, SIGMA 20 (2024), 055, 87 pp.; arXiv:2111.06645.
\bibitem{GZ2} S. Garoufalidis, D. Zagier, Knots and their related $q$-series, SIGMA 19 (2023), 082; arXiv:2304.09377.
\bibitem{I} M. Klingemann, A two-variable family containing the fifth-order mock theta functions, I: the exact formula and the volume rule, hexagon:2612.07757 (2026).
\bibitem{MR} E. McSpirit, L. Rolen, Quantum modular forms and resurgence, arXiv:2505.00799 (2025).
\bibitem{W} C. Wheeler, Modular $q$-difference equations and quantum invariants of hyperbolic three-manifolds, Dissertation, Universit\"at Bonn, 2023.
\bibitem{Wa} G. N. Watson, The mock theta functions (2), Proc. London Math. Soc. (2) 42 (1937), 274--304.
\end{thebibliography}
\end{document}